\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,longtable,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue]{hyperref}
\hypersetup{pdftitle={Nested Regular Subdivisions and the Limits of Polytopality},pdfauthor={Adam Guetz},pdfkeywords={chiseled secondary polytopes, regular subdivisions, secondary polytopes, cosmohedra, polytopality}}
\newcommand{\R}{\mathbb R}

\newtheorem{candidate}{Proof candidate}[section]
\newtheorem{definition}[candidate]{Definition}
\newtheorem{lettered}{Theorem}

\title{Nested Regular Subdivisions and\\the Limits of Polytopality}
\author{Adam Guetz\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628};
\texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}. See ``A note on process''
for authorship and review status.}}
\date{December 25, 2026}
\begin{document}
\maketitle
\begin{abstract}
A regular subdivision remembers one scale of a point configuration; a nesting of regular subdivisions remembers
several. Do the nestings form the face lattice of a polytope, as the regular subdivisions do? The poset of nestings
need not be polytopal: it fails already for six planar points and seven points on a sphere. Requiring all levels to
come from one regular history repairs these examples and most other tested failures, but not all. For the nine points
of $C(9,4)$ on the moment curve with parameters $0,\dots,8$, all 81,574 height-two intervals of the history lattice
are diamonds and every facet and vertex figure is the face lattice of a $3$-polytope, yet the lattice is not the face
lattice of any convex polytope: in a supposed four-dimensional realization, 27 incidence deductions involving 49
vertices and 58 facets force a vertex onto the hyperplane of a facet that does not contain it. We construct exact realizations for a range of polytopal examples, centred on five three-dimensional models that can be explored in an
accompanying viewer, among them the hexagon cosmohedron.
\end{abstract}

\section{Introduction}\label{sec:intro}
The central object is a polytope whose vertices are nested regular subdivisions of a point
configuration rather than single triangulations. It is obtained, when it exists, by cutting every
proper face of the secondary polytope, so each facet corresponds to a proper face. Meeting all the
prescribed cuts at once is a constrained realization problem: generic truncation depths usually split
the intended non-simple vertices and change the face lattice. We call such a polytope a \emph{chiseled
secondary polytope}.

\paragraph{The focal example.}
The central example is the moment curve in dimension four.

\begin{lettered}\label{thm:A}
Let $A$ consist of the nine points $(t,t^2,t^3,t^4)$, $t=0,\dots,8$, of $C(9,4)$. Its regular-history
lattice is a graded lattice of dimension four with $f=(3798,9312,7414,1900)$, all of whose 81,574
height-two intervals are diamonds, and every facet and every vertex figure of the lattice is the face
lattice of a $3$-polytope. The lattice itself is not the face lattice of any convex $4$-polytope.
\end{lettered}

Since the face lattice of a polytope determines its dimension, no convex polytope of any dimension has
this face lattice. The lattice, its diamonds and the polytopality of its facets and vertex figures are
exact finite computations; the last assertion is a geometric argument in dimension four
(Section~\ref{sec:localglobal}). Suppose the lattice were the face lattice of a convex 4-polytope. The
supporting hyperplanes of two distinct facets sharing a vertex meet in an affine 2-plane. Any three
distinct common vertices span it, since no three vertices of a convex polytope are collinear. Starting from one such 2-plane and one vertex off it, which together span a hyperplane $\Pi$, 27
applications of this rule force 49 vertices into $\Pi$. Four of them identify $\Pi$ with the hyperplane
of facet 9, yet vertex 88, which the lattice places off facet 9, is forced into $\Pi$ at the last step.
The argument uses 49 vertices and 58 facets, printed with their incidences in Appendix~\ref{app:c94};
the trace is checked exactly against the lattice, and the geometric step is also checked in Lean
(Section~\ref{sec:computations}). It uses that two distinct hyperplanes through a common point meet in
a 2-plane, which is where the dimension four enters.

\paragraph{Main results.}
\begin{itemize}
\item \emph{Polytopality} (Sections~\ref{sec:localglobal} and~\ref{sec:census}). The poset of locally regular nestings has
exact three-element intervals for six planar points, seven points on a sphere and $C(9,4)$, so it is not
a face lattice. Regular histories repair 32 of 42 tested failing inputs. The 22 repaired lattices of
corank three are face lattices of 3-polytopes; the 10 of corank four, including that of $C(9,4)$
(Theorem~\ref{thm:A}), are not. In contrast, all 29 corank-four
lattices in a census of configurations with a hyperplane through more than $k$ points meeting the
interior of the hull are realized, 28 rationally and one by a real certificate
(Appendix~\ref{app:real}).
\item \emph{Strict polar-square realizations} (Section~\ref{sec:rule}). Equal-coefficient
relations among normalized facet normals realize the specified configurations with eight and nine
points, including a five-dimensional moment polytope with 30,224 vertices, and every lattice class in
censuses of 422 eight-point and 35 nine-point configurations; Section~\ref{sec:open} states the
resulting positivity conjecture.
\item \emph{All-affine realizations} (Section~\ref{sec:realizations},
Appendix~\ref{every-polygon-affine-products-a-proof-candidate}). A realization is \emph{all-affine} when every
prescribed product facet, one whose combinatorial factorization has at least two factors that are not points, is an
affine product; other facets that are only combinatorially products are not constrained. The eight original
three-dimensional models have integer all-affine realizations, and every chiseled 3-polytope from $k+4$ points in
general affine position in $\R^k$, $k\le4$, has one. For $k=3,4$ this is conditional: it follows from a reduction to
drawings and an exhaustive computation, and the reduction rests on five premises whose arguments are not written out,
namely the identification of Gale and secondary walls, contraction to proper affine subsets, the exclusion of relevant
zeros, density away from irrelevant ones, and complete-flag chiseling. All-affine realizations also exist for the
four-dimensional $P(3,6)$ chiseling, the octagon and nonagon cosmohedra and, by an explicit parabola construction whose
lemmas are checked in Lean, the cosmohedron of every polygon.
\item \emph{Nonexistence in dimension four} (Section~\ref{sec:realizations}, Appendix~\ref{app:moment}).
No convex all-affine realization of the three spatial eight-point models, even with their facet normals free; 217 of the 292 eight-point
lattice classes are excluded in the same way, four are realized and 71 are undecided.
\item \emph{Fisher tracks}, an application (Section~\ref{sec:flows}). The tropical limit of the tracks has an explicit
order formula; catchment shares are ratios of positive Pl\"ucker coordinates of $\operatorname{Gr}(2,n)$;
and the track weights are the bending coefficients of a multiscale height.
\end{itemize}

\paragraph{Context.}
For a convex polygon the construction belongs to the theory of cosmohedra. Arkani-Hamed, Figueiredo and
Vaz\~ao introduced the geometric object, and Ardila-Mantilla, Arkani-Hamed, Figueiredo and Vaz\~ao
identify its face lattice with the reverse of the Matryoshka poset \cite{cosmo,combinatorics}; we use
the latter theorem and do not reprove it. A Matryoshka is a collection of subpolygons whose immediate
smaller members subdivide each nonminimal member.

The word \emph{chiseled} comes from \cite{combinatorics}, where the cosmohedron is obtained from the
associahedron by chiseling a bracket associahedron at each vertex (Section 1.2), and where the general
class of ``$X$ in $Y$'' polytopes, a polytope $Y$ chiseled at each vertex by a member of a family $X$, is
named (abstract, Section 1.6 and Appendix A). Here the word denotes a cut at every proper face of a
secondary polytope. For a convex polygon this recovers their construction
(Section~\ref{sec:definitions}); in general no instance of their class is asserted. Their ``$X$ in $Y$''
outlook assumes a simple base, whereas many secondary polytopes here are non-simple.

Replacing polygons by marked point configurations and dissections by regular subdivisions brings in
Jaume and Rote's recursively regular subdivisions and regularity trees \cite{jaume}, which are essential
prior context. Their object records recursively regular refinement; ours retains a family of nested
cells with its face order, and their work is not asserted to provide a polytope for this poset. Glew and
{\L}ukowski extend the cosmohedron to every graph associahedron, by blowing up every boundary to
codimension one \cite[Section~3]{gl}, and Forcey, Glew and Kim extend it to every acyclonestohedron,
with faces indexed by nested nestings on a building set \cite[Section~4]{fgk}. Those base families share
only the associahedron with the secondary polytopes, and no further comparison is made. This paper gives
a common account of the finite realizations, their incidence certificates and their geometric
interpretations; it makes no priority or novelty claim.

\paragraph{Status of the results and companion papers.}
Exact finite computations are distinguished throughout from numerical evidence, from recalled results
and from written arguments, which are proof candidates (see the note on process). A finite computation
does not become a uniform theorem by being certified. The Fisher-track discussion uses five results of
the companion preprint \cite{ltc} on laminar split tilings; they are cited where they are used. The
hyperbolic Coxeter realizations of these models and their billiards are treated in the companion paper
\cite{ccb}, and the compactification $K_n$ of the limiting catchments in \cite{ckn}.

\paragraph{Organization.}
Section~\ref{sec:definitions} defines the two notions of nesting. Section~\ref{sec:localglobal} gives
one small local failure, its repair by a common history, and the proof of Theorem~\ref{thm:A};
Section~\ref{sec:census} collects the other tested inputs. Section~\ref{sec:structure} describes the
faces of the nestings, and Section~\ref{sec:grassmannian} the hypersimplex $\Delta(3,6)$.
Sections~\ref{sec:existence}--\ref{sec:realizations} take up three separate questions: existence of a
convex realization, realization by a specific normal rule, and realization with prescribed affine
products. Section~\ref{sec:flows} applies the nestings to Fisher tracks, Section~\ref{sec:computations}
describes the computations and data, and Section~\ref{sec:open} collects open questions.

\section{Two notions of nesting}\label{sec:definitions}
Let $A\subset\R^k$ be a finite spanning marked configuration with $n$ points. A cell is a
full-dimensional marked subset $B\subseteq A$, together with its hull. A regular subdivision
is obtained by lifting the marked points to heights, taking lower faces and projecting their
maximal cells. All points on a lower face are recorded, even if they are not vertices of its hull,
and points above every lower face may be unused. So a nontrivial subdivision may consist of one
proper marked subset with the same hull; such unary divisions matter for interior points.
We use the standard correspondence between regular subdivisions and faces of the secondary polytope,
whose dimension is $d=n-k-1$ \cite{gkz}.

\begin{definition}[Regular Matryoshka]
Start with $A$. At a cell $B$, either stop, or choose a nontrivial regular covering subdivision
and continue independently inside its maximal cells. Retain the family of marked subsets,
deduplicated without the choices of heights or their history. Order families by reverse inclusion,
add a single empty face, and take $\{A\}$ as the whole face. One may stop at any cell, so the
minimal cells of a family need not be simplicial. A family is also called a nesting; the maximal
nestings are the families contained in no larger family.
\end{definition}
For a convex polygon this recovers the Matryoshka poset (the argument follows the
regular-history definition below; exact family comparisons agree).
Labels start at zero. Family totals include the whole face and exclude the added empty face;
displayed $f$-vectors exclude both.

The second notion asks for regularity of whole-configuration stages rather than of each refinement
separately.

\begin{definition}[Regular-history variant]
A regular history is a finite chain
\[
 \{A\}=S_0\prec S_1\prec\cdots\prec S_m
\]
of regular marked subdivisions of the whole configuration, each a proper
refinement of its predecessor. Several cells may be refined simultaneously.
Retain the union of their marked maximal cells, including $A$, and forget
the heights and the history. Deduplicate equal families, order them by
reverse inclusion and adjoin one empty face. The chain of length zero is
allowed. Marked unary divisions and stopping at nonsimplicial cells remain
allowed.
\end{definition}
Regularity is required at the stages of some history, not at every possible stopping frontier.
For a convex polygon every dissection is regular, so expanding all cells of a local hierarchy at each
depth gives a regular history; conversely, restricting a stage's height function to each refined
cell gives its local regular subdivision. So the two definitions agree for convex polygons. The
argument does not extend to arbitrary point sets in convex position.

The order itself has a description: the regular-history order is the quotient of the flag complex
of the secondary polytope, whose simplices are the chains of proper regular subdivisions, by equal
unions of cells. Every fibre is connected by inserting and deleting redundant stages, and inclusion
of flags generates inclusion of families. To see this, let $(x_i)_{i\le m}$ and $(y_j)$ be histories
such that every cell of the first is a cell of the second. Any two cells of their stages are nested or
have disjoint interiors. So if $S$ and $T$ are two of these stages, with heights $h$ and $h'$, then for
small $\varepsilon>0$ the height $h+\varepsilon h'$ induces their common refinement $S\vee T$, and each
cell of $S\vee T$ is a cell of $S$ or of $T$. Extend $(x_i)$ by the stages $x_m\vee y_j$. Then push
this path through the grid of all $x_i\vee y_j$ one square at a time, replacing $x_{i+1}\vee y_j$ by
$x_i\vee y_{j+1}$, until it begins with $(y_j)$, and drop the later stages. Because the first family
lies in the second, each cell of a replaced stage occurs in one of the two stages next to it. So every
deletion is redundant. The insertions add only cells of the second family, and they are redundant if
the two families are equal. The
computed orders agree with this on all 37 decided inputs.

For configurations in general affine position (no $k+1$ points on a common affine hyperplane;
interior points are allowed), common proper walls are simplices, so independent refinements cannot
split them inconsistently. The hypersimplex needs more care: a recursive positroidal subdivision can
cut a wall shared with an undivided neighbour, making a T-junction. The definition called D1 in
Section~\ref{sec:grassmannian} requires the final minimal cells to fit face to face, but not every
intermediate stopping section.

\paragraph{Named configurations.}
A name below always denotes the configuration given here. The \emph{hexagon} is the six points
$(t,t^2)$, $0\leq t\leq5$. \emph{Moment $n$} is the $n$ points $(t,t^2,t^3)$, $0\leq t\leq n-1$, and
$C(n,4)$ is the $n$ points $(t,t^2,t^3,t^4)$, $0\leq t\leq n-1$. \emph{Sphere $n$} is the first $n$ of the
nine rational points of the unit sphere
\[
\begin{array}{l}
(5/21,\,-4/21,\,20/21), (1/33,\,-8/33,\,32/33), (-6/19,\,-6/19,\,17/19), \\
(-2/51,\,14/51,\,49/51), (-2/3,\,1/3,\,2/3), (1/3,\,-2/3,\,2/3), \\
(18/83,\,-2/83,\,81/83), (16/101,\,-12/101,\,99/101), (18/91,\,-6/91,\,89/91)
\end{array}
\]
and \emph{interior $n$} is the first $n$ of the nine points, the four corners of a tetrahedron and then
five points inside it,
\[
\begin{array}{l}
(0,\,0,\,0), (40,\,0,\,0), (0,\,40,\,0), (0,\,0,\,40), (2,\,4,\,9), \\
(4,\,10,\,10), (2,\,6,\,12), (10,\,6,\,3), (12,\,9,\,11)
\end{array}
\]
Sphere $n$ and interior $n$ are used for $n=5,\ldots,9$; each extends the previous one by one point.
The \emph{perturbed octahedron} is the six points
\[
\begin{array}{l}
(104,\,-5,\,4), (-95,\,3,\,-3), (3,\,96,\,-1), \\
(0,\,-101,\,-3), (-5,\,-4,\,100), (-5,\,3,\,-103)
\end{array}
\]
Section~\ref{sec:census} uses two further families of inputs, named there and kept apart from
the above: \emph{constructed sphere $n$} for $n=7,\ldots,10$, the seven points displayed in that
section followed by $(7/57,\,8/57,\,56/57)$, $(-2/51,\,-14/51,\,49/51)$, $(6/31,\,5/31,\,30/31)$;
and \emph{extended $d$} in $\R^d$, $d=3,4,5$. \emph{Extended $3$} is the first $n$ of the ten points
\[
\begin{array}{l}
(1,\,0,\,0), (0,\,1,\,0), (0,\,0,\,1), (0,\,0,\,0), (-1,\,-2,\,-2), \\
(-3,\,-1,\,-3), (-4,\,-4,\,-1), (-15,\,19,\,-4), (-9,\,12,\,6), (-19,\,-16,\,-5)
\end{array}
\]
for $n=8,9,10$; the rational coordinates of extended $4$ and extended $5$ are not reproduced here.
Other inputs are named where they are used, with their coordinates.

\begin{figure}[htbp]\centering
\includegraphics[width=\linewidth]{figures/viewer_nesting.pdf}
\caption{The marked moment point set and its exact stored nesting at vertex 0, with 13 cells including the root; the leaf 0 1 2 3 is emphasized. The point set is drawn with the viewer's affine display map, and the tree is a layout of the viewer's nesting labels, containment relations and colours.}\label{fig:nesting}
\end{figure}

\section{A local failure, its repair, and the nine points}\label{sec:localglobal}
Unless explicitly identified otherwise, as regular-history realizations or, for $P(3,6)$, as
realizations of the face-to-face poset D1 of Section~\ref{sec:grassmannian}, our constructions use the
locally regular definition. That definition need not give a polytope face lattice. Requiring regularity of a whole-configuration history repairs
some examples and has exact counterexamples of its own. The distinction concerns which families are
admitted, before any choice of coordinates.

\paragraph{A small local failure.}
Consider the six planar points
\[
 (0,0),(9,0),(0,9),(2,2),(5,2),(2,5).
\]
They are nested homothetic triangles in general affine position; we call them the \emph{nested triangles}. With
zero-based point bitmasks, heights $(1,1,1,0,0,0)$ give the regular subdivision
$S=\{27,45,54,56\}$. Cell 27 has a regular subdivision into the two triangles
$\{11,26\}$. The primitive affine-dependence rows satisfy
\[
 c_{27}=(1,-1,0,-3,3,0),\quad
 c_{45}=(1,0,-1,-3,0,3),\quad
 c_{54}=(0,1,-1,0,-3,3),\qquad c_{27}=c_{45}-c_{54}.
\]
Keeping cells 45 and 54 whole therefore forces cell 27 flat. The local heights $(1,-1,-3,3)$ on its
labels $(0,1,3,4)$ have circuit evaluation 20, so this refinement cannot be glued while the other root
cells stay whole. For $A_0=\{63\}$, $B=A_0\cup S$ and $D=B\cup\{11,26\}$, exactly four of the 64
subfamilies between $A_0$ and $D$ pass the covering-volume test, and the fourth, $D\setminus\{27\}$,
is excluded by the identity. Thus $[D,A_0]=\{D,B,A_0\}$ in reverse inclusion. In a polytope face
lattice every height-two interval is a diamond, with two middle elements; this one has only one.

\begin{figure}[htbp]\centering
\includegraphics[width=\linewidth]{figures/viewer_planar_counterexample.pdf}
\caption{An exact planar counterexample to the local nesting definition:
six points in nested homothetic triangles. The regular subdivision $S$ has
four cells; its highlighted quadrilateral admits a regular subdivision into
two triangles. Keeping the other cells whole forces that quadrilateral flat,
so this local refinement does not glue to a regular subdivision of
the whole configuration.}\label{fig:planar}
\end{figure}

\paragraph{Its repair by a common history.}
Under the regular-history definition the family $D$ is not admitted. In a history with union $D$, triangles 11 and 26 would both occur in the final stage, since neither admits further refinement. The only cells of $D$ available to cover the rest are 45, 54 and 56, all three required. But $\{11,26,45,54,56\}$ is not regular by the identity above. Thus no such history exists, and the three-element interval disappears. The regular-history poset of the nested triangles is a graded lattice with
$f=(78,126,50)$ whose 504 height-two intervals are all diamonds, and it is the face lattice of a
$3$-polytope with an exact rational realization (Section~\ref{sec:census}).

\paragraph{The nine points.}
The nine points $p_i=(i,i^2,i^3,i^4)$, $0\leq i\leq8$, of Theorem~\ref{thm:A} have the same local
obstruction. In bitmask notation put
\[
 A_0=\{511\},\quad S=\{63,103,313,365,455,460,504\},\quad
 B=A_0\cup S,\quad D=B\cup\{31,55,61\}.
\]
Both recursive subdivisions are regular. Among 1,024 subfamilies containing
the root, only $A_0,B,D$ and $D\setminus\{63\}$ cover by volume. The last is
nonregular because
\[
 c_{63}=-\frac9{16}c_{365}+\frac5{16}c_{455}-c_{504}.
\]
Thus $[D,A_0]$ has one middle element. These examples fail through global regularity after
flattening, not through a mismatch on common walls. Regular histories repair the nine points as well,
but the repaired lattice is not polytopal.

\paragraph{The history lattice of $C(9,4)$.}
For the specified $C(9,4)$, the regular-history poset is a graded lattice of
dimension four, with 22,425 nonempty families and
\[
 f=(3798,9312,7414,1900).
\]
All 81,574 height-two intervals are diamonds. On this input, requiring only the finest frontier to
be regular gives the same families. Requiring every stopping frontier to be regular gives 22,375
families, 48 non-diamonds and saturated chains of lengths two and five, which is not a graded
polytope face lattice.

\paragraph{The flag polytope and its contraction.}
The exact secondary polytope of $C(9,4)$ has vector $(353,809,597,141)$.
Cutting all 1,900 proper faces gives its complete-flag polytope, with
\[
 f=(10632,21264,12532,1900).
\]
Its 10,632 flags form 3,798 connected fibres over the regular-history vertices. Contracting 7,464
flag edges gives the target lattice: 13,800 retained edges map onto its 9,312 edges, and all 46,329
partial flags have the expected face images. This is an exact combinatorial contraction, not a
geometric one.

Could a convex $4$-polytope realize these incidences with different facet hyperplanes in $\R^4$? In any
such realization the incidences would force a vertex onto the hyperplane of a facet to which it does
not belong.

\paragraph{Proof of Theorem~\ref{thm:A}.}
The face vector and the 81,574 diamonds were computed above. Every facet and every vertex figure of this lattice is the face lattice of a
3-polytope: its graph is planar and 3-connected and its embedding's faces are the
lattice's 2-faces. The lattice is nevertheless not the face lattice of any convex
4-polytope. Suppose a realization exists. Distinct facets
have distinct supporting hyperplanes, and two of them sharing a vertex meet in an affine
2-plane. No three distinct vertices of a convex polytope are collinear, so three distinct
vertices in such a 2-plane span it. A vertex not incident to a facet lies strictly off its
hyperplane. The fourteen vertices on facets 31 and 181 span the 2-plane
$H_{31}\cap H_{181}$; vertex 548 lies off it, so with them it spans a hyperplane $\Pi$.
Each of 27 propagation steps names two facets and three vertices already known to lie in
$\Pi$ and on both facets; their common 2-plane then lies in $\Pi$, and so does every vertex
on both facets. For instance, the first step uses facets 956 and 1659: vertices 548, 1270 and 1272 lie
on both and are already in $\Pi$, so $H_{956}\cap H_{1659}\subset\Pi$, and vertices 586 and 592, which
also lie on both facets, are forced into $\Pi$. The 27 steps are listed in
Table~\ref{tab:c94steps} of Appendix~\ref{app:c94}. They force 34 further vertices into $\Pi$, 49 in all. Among them, vertices 3784, 3786
and 3791 lie on facets 9 and 708, and vertex 3789 lies on facet 9 but not on facet 708; their
affine span is $H_9$, so $\Pi=H_9$. Vertex 88 is among the forced vertices, so it lies on
$H_9$, although it is not incident to facet 9. This contradiction excludes every realization.
The finite trace, with 49 vertices and 58 facets, is checked exactly against the incidence and
printed in Appendix~\ref{app:c94}; its certificate and checker accompany the paper, and the geometric
step is also checked in Lean (Section~\ref{sec:computations}).

\paragraph{What is computed and what is argued.}
The enumerated inputs are exact finite computations: the regular subdivisions of $C(9,4)$ and its
regular-history lattice, with its face vector and its 81,574 diamonds; the planarity and
3-connectivity of the graphs of its facets and vertex figures, and the agreement of their embeddings'
faces with the lattice's 2-faces; and the labelled incidences of the 49 vertices and 58 facets of the
trace, from which each step's facets, anchors and forced vertices are read. The rest is geometric:
Steinitz's theorem for the facets and vertex figures, and, for the non-realizability, the three facts
used at each step, namely that the supporting hyperplanes of two distinct facets sharing a vertex meet
in an affine 2-plane, that three distinct vertices in that plane span it, and that a vertex off a facet
lies strictly off its hyperplane. The first of these is where dimension four enters.

\section{The census of failures and repairs}\label{sec:census}
This section collects the other tested inputs: further local failures, the lattices that regular
histories repair, and the corank-four lattices that remain non-polytopal.

\paragraph{Further local failures.}
The same mechanism occurs for \emph{constructed sphere $7$}, seven rational points on the unit sphere in $\R^3$:
\[
 (0,0,1),(1,0,0),(4/5,0,3/5),(0,1,0),(0,3/5,4/5),
 (-2/3,-2/3,1/3),(-4/9,-4/9,7/9).
\]
They are in convex and general affine position, and exact lower-hull, volume and affine-dependence
checks again leave a three-element interval. This input differs from sphere $7$, the realized model
below; convex position in space does not prevent the local failure.

Such failures are not rare. Among 4,842,000 seven-point configurations in $[-4,4]^3$ the exact tests
found 8,531 failures; among the subdivisions of $C(9,4)$, $C(10,4)$ and $C(10,5)$ the dependent-cell
counts are $1/1,901$, $23/43,395$ and $2/6,265$ (these denominators count subdivisions). These are
finite surveys, not population frequencies. That recursively regular subdivisions need not be
regular is known \cite[Proposition 2.7 and Appendix E]{jaume}, as are nonregular triangulations of
$C(9,4)$ at parameters $1,\ldots,9$ \cite[Lemma 4.9]{cyclicfiber}; these statements do not by
themselves give the intervals above.

\paragraph{What regular histories repair.}
The nested triangles and constructed sphere $7$ become graded lattices with vectors
$(78,126,50)$ and $(114,186,74)$ and 504 and 744 diamonds. Altogether, regular histories give
all-diamond graded lattices on 32 of the 42 tested failing local inputs. This repairs the tested
poset defects; it does not by itself realize the repaired lattices.

\paragraph{The repaired lattices of corank three are polytopal.}
The two small repaired lattices have rank three. Their graphs are planar and 3-connected, and each
lattice is the face lattice of its graph's embedding, so by Steinitz's theorem \cite{ziegler} each is
the face lattice of a 3-polytope. Both have exact rational realizations, built from a Tutte embedding
of the dual graph, a Maxwell--Cremona lift and exact supports. An independent exact enumeration of
the vertices of each inequality description finds 78 and 114 vertices, every plane a facet, and
incidences and edges matching the lattices. So regular histories give polytopes on inputs where the
local definition fails. In neither realization is any of the 33 and 48 quadrilateral facets a
parallelogram.

The other twenty repaired lattices of corank three are polytopal as well. Eighteen are seven-point
inputs whose lattices are isomorphic to that of constructed sphere $7$, so its realization,
relabelled, realizes each. The two Gale inputs, with $f=(194,332,140)$ and $f=(290,508,220)$, have
their own exact rational realizations, each checked by complete vertex enumeration. With the ten
lattices of corank four treated below, all 32 repaired lattices are decided: the 22 of corank three
are face lattices of $3$-polytopes and the 10 of corank four are not.

Neither of the two small lattices has an all-parallelogram realization at all.
Regard outward facet normals as points of the projective plane. A parallelogram
facet with cyclic neighbours $A,B,C,D$ puts $A$, the facet and $C$ on one projective
line, and likewise $B$, the facet and $D$. Facets sharing a vertex have distinct
normals, at most two facets share a normal (as $\pm n$), the normals at a vertex span
$\R^3$, and two lines through two distinct points coincide. Branching on which facets
share a normal up to sign, every branch ends either with three facets sharing a normal or
with all facets at some vertex on one line: 7 and 9 search nodes for the planar and
spherical lattices. Every step is elementary and the finite search is exact; as a control, the same
search refutes none of the 54 three-dimensional lattices with known all-parallelogram witnesses.
Of the twenty-two polytopal repaired lattices, twenty-one therefore have no all-parallelogram
realization: the eighteen seven-point lattices through their isomorphism with constructed sphere
$7$, and the Gale input with $f=(290,508,220)$ by the same search. The Gale input with
$f=(194,332,140)$ is open: the one surviving branch of the search is equivalent to the real
feasibility of an explicit system of 239 variables, 119 cubic equalities and 26,496 strict cubic
inequalities.

\paragraph{The remaining counterexamples.}
Ten of the 42 inputs still fail: $C(10,4)$; the extended inputs in $\R^3$ at $n=8,9,10$, in $\R^4$
at $n=9,10$ and in $\R^5$ at $n=10$; and constructed sphere $n$ at $n=8,9,10$. Each has an exact
three-element interval, a missing join in family-inclusion order (a missing meet in reverse
inclusion), and a failure of grading; the $C(10,4)$ census has 496 non-diamonds among 7,407,562
height-two intervals. Five interval certificates were checked independently: $C(10,4)$, constructed
sphere $8$, and the extensions in dimensions three, four and five at $n=8,9,10$. Not every ten-point
census is complete, but the standalone intervals suffice. So neither definition is polytopal in
general.

\paragraph{Agreement on realized comparison models.}
The exact local--history comparison covers 15 specified configurations: $C(8,4)$; moment
$n=5,\ldots,9$; sphere and interior $n=5,\ldots,8$; and the perturbed octahedron. Every local family
there passes even the stronger all-frontiers test. With the convex-polygon argument, this explains
why the two definitions agree on the realized models; it says nothing about other configurations of
the same sizes. Unless explicitly identified otherwise, our constructions use the local definition.
The exceptions are the regular-history realizations of the repaired corank-three lattices above and
of the corank-four census below, and the $P(3,6)$ model of Section~\ref{sec:grassmannian}, which
realizes the face-to-face poset D1.

\paragraph{Further corank-four lattices.}
Nine more of the 42 inputs have repaired corank-four lattices that are not polytopal. Eight are nine
points on the moment curve in $\R^4$ with parameters symmetric about zero, for example
$0,\pm2,\pm10,\pm11,\pm17$. Each has exactly the regular subdivisions of $C(9,4)$, as labelled sets,
so its regular-history lattice is that of $C(9,4)$ and the argument of Section~\ref{sec:localglobal} applies. The ninth is
$C(10,5)$, at parameters $0,\ldots,9$: the same propagation, from a seed pair of facets through 22
steps, forces a vertex onto the hyperplane of a facet it does not lie on, and its finite trace is
checked exactly against the incidence.

Say that a configuration satisfies W if no hyperplane through more than $k$ of its points meets the
interior of its convex hull; points in general position, such as these ten inputs, satisfy it. A
census of corank-four configurations with positive excess, built for the companion paper \cite{ccb},
includes seven points in the plane with three, four or five of them on a line through the interior of
the hull, so that W fails. For the 29 corank-four configurations of the census in which W fails, 28
regular-history lattices have exact rational 4-polytope realizations, and the last has a real
realization given by a certificate, with coordinates known only to within a small ball
(Appendix~\ref{app:real}). So none of the 29 is non-polytopal, while the 10 obstructed inputs above
all satisfy W. Whether W separates the two cases in corank four is open.

\section{Structure: cuts, nested sets and flags}\label{sec:structure}
Building sets and nested sets are used in the sense of De~Concini--Procesi and of
Feichtner--Kozlov for lattices, and of Postnikov for nestohedra
\cite{deconcini,feichtner,postnikov}. For a subdivision $S$, let $L_S=[S,\{A\}]$ in the
regular-coarsening order. The relevant building set is \emph{relative}:
\[
 G_S=\{x\in L_S\setminus\{S\}:\text{$x$ has exactly one cell not already in $S$}\}.
\]
A nested set contains no antichain of at least two elements whose join belongs to $G_S$.
Remove the mandatory top to obtain the reduced nested complex, and take reverse inclusion
for the nonempty faces of its dual object. The tested factorization reads
\begin{equation}\label{eq:factor}
 \operatorname{cut}(S)\simeq
 \prod_{\substack{C\in S\\C\text{ non-simplicial}}}\mathcal M(C)
 \;\times\;\mathcal N(L_S,G_S)^* .
\end{equation}
Here each factor includes its whole face but excludes its artificial empty face; one empty
face is added to the full product. The map unions the chosen cell families, all cells of $S$,
the root and the cells of the selected coarsenings. Equality of the image, injectivity and both
orders were checked, not merely equality of vertex counts. Across moment, sphere and interior
$n=8$ and the perturbed octahedron, this gives 460 vertex-cut and 2,384 proper-face-cut tests;
equation~\eqref{eq:factor} is reported at this finite scope only.

Counting absolute non-simplicial cells gives the wrong rule. For the hexagon, consider
$S=0123/034/045$ and $x=0123/0345$. The interval $[S,x]$ has two elements, but $x$ has two
non-simplicial cells and the absolute rule omits its atom. Relative to $S$, only $0345$ is new, which
is why the building set must be relative.

Every complete flag in the tested secondary polytopes builds a maximal nesting. The fibre over a
maximal nesting, the set of complete flags that build it, is identified with the linear
extensions of the inclusion tree of its internal cells, the cells that are split, with ancestors
before descendants. Write $\#C$ for the number of marked points of a cell $C$. With $d=n-k-1$, the
tested tree has $d$ internal nodes, and the subtree at $C$ has $\#C-k-1$ nodes. Thus the flag
multiplicity of the nesting is
\begin{equation}\label{eq:hook}
 \frac{d!}{\prod_{C\text{ internal}}(\#C-k-1)}.
\end{equation}
This is the tree hook-length expression for the identified fibres. The finite comparisons also
cover $C(6,4)$, $C(7,4)$ and $C(8,4)$; no general flag theorem is inferred.

For moment $n=8$, fibre sizes $1,2,3,6$ occur $672,288,576,144$ times, respectively, giving
$3,840$ flags over $1,680$ vertices. In the hexagon and the three seven-point models, the degree-four
vertices are exactly the two-level nestings: there are $12,36,36,44$ for the hexagon, moment,
sphere and interior configurations. Edge-source cuts are squares. The $C(8,4)$ model has
72 degree-four and 112 degree-three vertices. Vertex cuts need not have four or more sides:
the interior $n=7$ model also has one triangular vertex cut.

\paragraph{Combinatorial products and affine products.}
The factorization is combinatorial, and the exact realizations usually do not make the prescribed
products affine Cartesian products (Table~\ref{tab:affine}). A prescribed product is a facet whose
factorization~\eqref{eq:factor} has at least two factors that are not points; in dimension three
these are the edge cuts and the cuts of square faces whose subdivision has two corank-one cells.
A realization is \emph{all-affine} if every prescribed product facet is an affine product, that is,
a Cartesian product of polytopes of its factors, up to translation, with the factor ranks adding
to the dimension of the facet. Only the prescribed products are required; not every abstract
product, such as every combinatorial cube, need be a parallelepiped (Section~\ref{sec:grassmannian}).
In dimension three every abstract product is a quadrilateral, and a realization is
\emph{all-parallelogram} if every quadrilateral facet is a parallelogram; this makes every abstract
product affine, so it implies all-affine. All-affine constrains only the prescribed products, which
can be fewer than the abstract ones: moment $n=7$ has 48 prescribed and 54 abstract products.
The last row of the table is the four-dimensional D1 model over $P(3,6)$ of
Section~\ref{sec:grassmannian}, where the factorization holds as a bijection of face posets on only 49
of the 228 facets; its 39 prescribed products are those among the 49 with at least two non-point
factors, against 168 abstract products, so all-affine there constrains 39 facets, not 168. Exact certificates show that all products cannot be made affine while each recorded normal
system is kept. Changing the normals removes the obstruction for the three-dimensional models, the
octagon and $P(3,6)$ (Section~\ref{sec:realizations}).
\begin{table}[htbp]\centering
\begin{tabular}{lrr}\toprule
Model & Affine/prescribed products & Affine/all abstract products\\\midrule
Compact hexagon & 4/24 & 4/24\\
Moment $n=7$ & 12/48 & 12/54\\
Sphere $n=7$ & 9/48 & 9/54\\
Interior $n=7$ & 11/54 & 11/61\\
$C(8,4)$ & 18/82 & 18/98\\
Moment $n=8$ & 0/558 & 0/600\\
Compact $P(3,6)$ & 25/39 & 80/168\\\bottomrule
\end{tabular}
\caption{Exact affine-product tests, excluding vacuous one-factor products.}\label{tab:affine}
\end{table}
If the residue and product rules for canonical forms \cite{positive} hold in the form recalled, then
on an affine-product facet the residue of the canonical form factors, with compatible orientations;
combinatorial factorization alone gives no such identification. Numerical density comparisons on
hexagon squares, two $P(3,6)$ facets and a separately constructed dodecagon prism agree to within
$4\cdot10^{-12}$; these are numerical evidence only.

\section{The Grassmannian side}\label{sec:grassmannian}
The positive tropical Grassmannian $\operatorname{Trop}^+\operatorname{Gr}(3,6)$ is a fan with
vector $(16,66,98,48)$ \cite[Proposition 6.1]{speyer}. Write
$P(3,6)$ for the four-dimensional polytope whose normal fan it is; its vector is
$(48,98,66,16)$. The cells of the corresponding subdivisions are positroid polytopes in the
hypersimplex $\Delta(3,6)=\{x\in[0,1]^6:\sum x_i=3\}$.

Unfiltered recursive positroidal subdivisions give 8,389 families, but the poset is nongraded and
has height-two intervals with only one middle element, so it is not the face poset of a polytope.
Splitting one half along a wall shared with the unsplit other half produces the T-junction
obstruction. Requiring that the final cells be face to face (call this D1) retains 3,937 families,
with vector $(800,1740,1168,228)$. Requiring every section to be face to face (D2), or every section
to be regular (D3), gives the same 1,765-family poset in this test; it is nongraded, and 126 of its
4,864 height-two intervals do not have exactly two middle elements. So stronger compatibility can
remove necessary faces.

D1 does not recover the point-configuration structure formulas: only 4 of 48 vertex cuts and
49 of 228 full facet products agree; 101 relative-building intervals and 648 of 800 hook
formulas fail. Nevertheless, all 1,176 base flags reach the 800 vertices, with fibre sizes
$1,2,6$ occurring $552,216,32$ times. These differences are combinatorial and persist in every
realization.

\paragraph{Through $m=2$ T-duality.}
Under the shift $\hat\pi(i)=\pi(i-1)$ of {\L}ukowski, Parisi and Williams
\cite[Definition 5.1]{lpw}, a positroid polytope in $\Delta(3,6)$ with decorated permutation $\pi$
corresponds to the positroid cell of $\hat\pi$, of rank one less, whose image under the data $Z$ is a Grasstope of the amplituhedron $\mathcal A_{6,2,2}(Z)$; the tiles and
chambers are those of Parisi, Sherman-Bennett and Williams \cite{psbw}. For $Z(t)=(1,t,t^2,t^3)$,
$t=0,\dots,5$, and for the same matrix with last entry $128$ in place of $125$, all 904 stored
divisions of the 120 full-dimensional cells of $\Delta(3,6)$ transport to dissections of
$\mathcal A_{6,2,2}(Z)$. Requiring pieces that meet in codimension one to share a maximal positroid
boundary then selects exactly the 3,937 of 8,389 families of D1. So D1 is equally the poset of nested
good dissections of $\mathcal A_{6,2,2}(Z)$ for these data, and the T-junction persists: two exact
points of the open common facet have $p_{26}=-528$ and $p_{26}=+432$, with $p_{35}=0$ and every other
twistor nonzero. At $k=1$ the same construction on $\Delta(2,6)$ gives the hexagon's cosmohedron, with
231 families. The finite classification is exact, and the transport argument specializes the tile
results of \cite{lpw,psbw}. The condition is sensitive to its setting: on the data-free set $G$
for $(n,k,m)=(6,2,2)$ of \cite{psbw}, the literal version for whole closures keeps only the root
family, since every chamber closure contains every coordinate two-plane.

\begin{figure}[htbp]\centering
\includegraphics[width=\linewidth]{figures/viewer_p36.pdf}
\caption{Schlegel displays of the chiseled and integer all-affine $P(3,6)$ realizations, using the same labelled base facet. Their exact face vector is (800, 1740, 1168, 228). In the all-affine coordinates, 736 of the 822 quadrilateral two-faces are parallelograms, counted exactly before projection. Perspective projection generally changes parallelism. The base facet has label 44 in the viewer's zero-based facet order.}\label{fig:p36}
\end{figure}

The compact model is a genuine chiseling of $P(3,6)$ in its base coordinates. Every one of its
228 normals attains its base minimum exactly on the prescribed face, and every inward depth
is positive. The 16 base-facet normal directions are retained. Its reduced denominators are at
most 600, and an affinely equivalent integer presentation has coordinates bounded by 2,988. (An
earlier large-coordinate realization had an exact rank-32 obstruction to labelled affine
repositioning in the base cones; the compact construction changes the shape, so the two do not
conflict.)

The label group is $D_6\times C_2$, of order 24. Only reversal composed with duality acts
linearly on the fixed base rays, and the compact model realizes this involution. Nothing here
excludes a different realization with all 24 symmetries.

\section{Existence of convex realizations}\label{sec:existence}
The five three-dimensional models in the viewer are rational realizations with exact labelled
vertex--facet incidences. The dimension of the point configuration differs from that of its secondary
polytope: $C(8,4)$, for instance, has a three-dimensional secondary polytope
(Figures~\ref{fig:moment}--\ref{fig:cyclic}).

The viewer drawings (Figures~\ref{fig:moment}--\ref{fig:cyclic} and~\ref{fig:hex}) compare exact
chiseled and all-affine models.
\begin{figure}[htbp]\centering
\includegraphics[width=\linewidth]{figures/viewer_moment3_n7.pdf}
\caption{Moment n = 7 in its chiseled and integer all-affine realizations. The common exact face vector is (120, 198, 80). All 54 quadrilateral facets of the all-affine realization are parallelograms (green), against 12 in the chiseled coordinates. Each panel has its own affine display map, which preserves parallelism but not angles or relative scale.}\label{fig:moment}
\end{figure}
\begin{figure}[htbp]\centering
\includegraphics[width=\linewidth]{figures/viewer_sphere3_n7.pdf}
\caption{Sphere n = 7 in its chiseled and integer all-affine realizations. The common exact face vector is (120, 198, 80). All 54 quadrilateral facets of the all-affine realization are parallelograms (green), against 9 in the chiseled coordinates. Display maps as in Figure~\ref{fig:moment}.}\label{fig:sphere}
\end{figure}
\begin{figure}[htbp]\centering
\includegraphics[width=\linewidth]{figures/viewer_interior3_n7.pdf}
\caption{Interior n = 7 in its chiseled and integer all-affine realizations. The common exact face vector is (128, 214, 88). All 61 quadrilateral facets of the all-affine realization are parallelograms (green), against 11 in the chiseled coordinates. Display maps as in Figure~\ref{fig:moment}.}\label{fig:interior}
\end{figure}
\begin{figure}[htbp]\centering
\includegraphics[width=\linewidth]{figures/viewer_cyclic4_n8.pdf}
\caption{$C(8,4)$ in its chiseled and integer all-affine realizations. The common exact face vector is (184, 312, 130). All 98 quadrilateral facets of the all-affine realization are parallelograms (green), against 18 in the chiseled coordinates. Display maps as in Figure~\ref{fig:moment}.}\label{fig:cyclic}
\end{figure}

Table~\ref{tab:models} collects the principal exact models. Each is a specified configuration, not
every point set of the same size, and different coordinate realizations of one labelled type count
once. The small entries are elementary constructions or exact polygonal face posets.
\begin{table}[htbp]\centering\small
\begin{tabular}{ll}\toprule
Configuration & $f$-vector\\\midrule
Moment $n=5$ & $(2)$\\
Moment $n=6$ & $(12,12)$\\
Hexagon & $(72,114,44)$\\
Moment $n=7$ & $(120,198,80)$\\
Sphere $n=7$ & $(120,198,80)$\\
Interior $n=7$ & $(128,214,88)$\\
$C(6,4)$ & $(2)$\\
$C(7,4)$ & $(14,14)$\\
$C(8,4)$ & $(184,312,130)$\\
Moment $n=8$ & $(1680,3936,2960,704)$\\
Sphere $n=8$ & $(1648,3840,2864,672)$\\
Interior $n=8$ & $(2080,5028,3944,996)$\\
Octagon & $(6704,18528,18040,7116,902)$\\
Regular moment $n=9$ & $(30224,92600,103032,48836,8182)$\\
$P(3,6)$ D1 & $(800,1740,1168,228)$\\\bottomrule
\end{tabular}
\caption{Exact finite models. The D1 construction is discussed in
Section~\ref{sec:grassmannian}.}\label{tab:models}
\end{table}

\paragraph{Three questions.}
Existence of a convex realization, realization by a specific rule for the facet normals, and
realization in which the prescribed product facets are affine products need different evidence, and
this section and the next two keep them apart. Existence is shown by exact rational witnesses: the
models of Table~\ref{tab:models}; the repaired lattices of corank three (Section~\ref{sec:census});
the compact $P(3,6)$ model (Section~\ref{sec:grassmannian}); the strict polar-square witnesses with
eight and nine points (Section~\ref{sec:rule}); and the all-affine witnesses of
Section~\ref{sec:realizations}. Section~\ref{sec:rule} treats one specific normal rule, and
Section~\ref{sec:realizations} the prescribed affine products.
\paragraph{Counts at nine points.}
The regular moment $n=9$ count is 30,224, obtained by both direct recursion and nested-set
summation. There are 972 triangulations, 971 regular, and secondary vector
$(971,2792,2914,1298,207)$. The counts $2,12,120,1680$ for $n=5,\dots,8$ equal $(2m)!/m!$ with
$m=n-4$, the vertex counts of Kapranov's permutoassociahedra \cite{kapranov}; that pattern would give
30,240 and fails here. We do not know a bijection assigning the difference 16 to the nonregular
triangulation. Allowing all subdivisions gives 30,176 maxima: 80 formerly maximal regular families
extend, while 32 new maxima appear, so $30224-80+32=30176$; for $n=5,6,7,8$ both counts are
$2,12,120,1680$. The exact moment $n=9$ polytope realizes the regular poset, not this enlarged one.
The sphere and interior configurations with nine points give 28,736 and 42,256 regular maxima.

\section{Realization by a normal rule}\label{sec:rule}
This section asks when one specific linear rule for the facet normals, the polar-square rule,
realizes a lattice, and records restricted constructions that fail.
\paragraph{The conditional construction.}
At a codimension-three face on exactly four facets, the dual two-face is a quadrilateral.
With the origin in the interior, write the facet inequalities in the normalized outward form
$N_f\cdot x\leq1$; this convention is used for the polar-square rule throughout. In the
quadrilateral's cyclic order impose
\begin{equation}\label{eq:square}
 N_a+N_c=N_b+N_d.
\end{equation}
This equal-coefficient condition is an ansatz, not an identity that every realization satisfies. It
is linear and homogeneous, so it holds for the outward normals exactly when it holds for the inward
ones, but it is not invariant under rescaling single rows, so it constrains the normalized normals.
Let $C$ be the matrix of all such relations and let the columns of $K$ be a basis of its rational
kernel. Each relation has coefficient sum zero, so the constant vector lies in the kernel.

\begin{candidate}[Incidence recovery under rank hypotheses]
If every intended vertex restriction $K_I$ has rank $d$, and $N=KU$ has rank $d$ on the same
restriction, then $N_Ix=\boldsymbol1$ has a unique solution. All its intended incidences hold.
\end{candidate}
\begin{proof}[Proof candidate]
The columns of $N_I$ lie in the column space of $K_I$ and have the same dimension, hence the
spaces coincide. The restriction of the constant vector lies in this space, giving consistency.
The $d$ columns of $N_I$ are independent, giving uniqueness. Rational $U$ gives rational vertices.
\end{proof}
Strict non-incident slacks, boundedness and the whole face lattice still have to be checked, so this
is not an existence theorem. The strict normalized rule succeeds for the three $n=8$ configurations,
the octagon, and the specified moment, sphere and interior configurations with nine points.
For moment $n=8$, the $1,440\times704$ relation matrix has rank 576 and kernel dimension 128.
For moment $n=9$ the kernel basis $K$ is $8,182\times326$. A rational $326\times5$ matrix $U$
on the grid $10^{-12}$ gives normals $N=KU$, and the witness is $\{x:N_f\cdot x\leq1\}$;
in inward form, $-N_f\cdot x\geq-1$ with every support $-1$. All 44,208 relations hold
exactly; each of the 30,224 vertices is the unique solution of its incidence system, with
246,992 tight incidences in all; and all 247,045,776 non-incident slacks are positive. Here the
slack of facet $f$ at vertex $v$ is $1-N_f\cdot x_v$, in this normalization with every support equal
to one, and its exact minimum over the non-incident pairs of this witness is a rational number of
about $8.0214\cdot10^{-5}$. The bounded hull has exactly these vertices.

An earlier moment $n=9$ construction imposed the relations on complete rows $(N_f,h_f)$ of
inequalities $N_f\cdot x\leq h_f$, with variable supports. None of its 44,208 identities survives
the normalization $h_f=1$, and bounded strict searches started near it stalled; those were optimizer
stalls, not obstructions. Floating-point screens found no local obstruction either: no non-incident
slack is fixed by $K$ alone, and the vertex-local Farkas programs are infeasible at every vertex.
The searches show that the feasible region is thin. Measured in floating point on a realization of
the earlier, variable-support kind, an intermediate point of the search with slacks
$h_f-N_f\cdot x_v$, 3,697 vertices have a non-incident slack below
$3\cdot10^{-5}$. This measurement concerns that earlier realization, not the strict witness above,
whose smallest slack is larger. The screens and this measurement are evidence only.

\paragraph{Strict-rule realizations at nine points.}
For the sphere and interior configurations the full lattices have vectors
$(28736,87216,95808,44588,7262)$ and $(42256,134528,157160,79436,14550)$, and all their height-two
intervals are diamonds. The square-relation matrices have 38,472 and 82,224 rows, ranks 6,936 and
14,224, kernel dimension 326 in each case, and local rank 5 at every vertex. Both configurations
have exact rational strict-rule realizations: a $326\times5$ matrix $U$ on the grid $10^{-12}$ gives
$N=KU$ with every outward support 1, and all square relations hold exactly. The sphere realization
has 228,256 tight incidences and 208,452,576 strictly positive non-incident slacks; the interior
realization has 383,296 and 614,441,504. The exact minimum slacks are approximately
$9.33607749816\cdot10^{-7}$ and $2.17345813987\cdot10^{-8}$, and exact hull enumeration establishes
boundedness and equality with the intended vertex sets. So both are five-dimensional polytopes.
(Two particular rounded projections of normalized GKZ-derived normals have exact negative slacks;
those failures exclude only those candidates.)

\paragraph{The rule on the $C(9,4)$ lattice.}
The strict equal-support polar-square rule already fails on the $C(9,4)$ history lattice of
Theorem~\ref{thm:A}, for a simpler reason than the theorem: twelve signed genuine square relations sum to $e_{178}-e_{198}$, forcing
two facet normals to be equal although vertex 1408 lies on only one of the two facets, and equal
supports would then give a forbidden zero slack.

\paragraph{Flags, deformations and earlier obstructions.}
Several exact simple flag models are useful intermediates (Table~\ref{tab:flags}); flattening
selected edges gives the intended non-simple models when the normals are compatible. Earlier
moment $n=8$ failures are explained in this restricted sense: 1,440 edges must lie on four facets,
while the baseline normals violate 338 necessary rank conditions. The 31 degeneration certificates
and four direct systems apply only to their tested normals. Literal wall-coordinate pullbacks lose
dimension at three moment $n=7$ and 49 moment $n=8$ cones, and a tested global placement at $n=8$
fails the fan intersection axiom.

\begin{table}[htbp]\centering\small
\begin{tabular}{ll}\toprule
Simple intermediary & $f$-vector\\\midrule
Hexagon flag truncation & $(84,126,44)$\\
Moment $n=7$ flag truncation & $(156,234,80)$\\
$C(8,4)$ flag truncation & $(256,384,130)$\\
Moment $n=8$ flag truncation & $(3840,7680,4544,704)$\\
Sphere $n=8$ flag truncation & $(3648,7296,4320,672)$\\
Interior $n=8$ flag truncation & $(5520,11040,6516,996)$\\
$P(3,6)$ flag truncation & $(1176,2352,1404,228)$\\
Sphere $n=7$ simple flag seed & $(156,234,80)$\\
Interior $n=7$ simple flag seed & $(172,258,88)$\\\bottomrule
\end{tabular}
\caption{Exact finite intermediary models.}\label{tab:flags}
\end{table}
In 33 tested Minkowski-sum constructions, direct sum fans fail the required coarsening, and a
93-summand certificate excludes the specified secondary-sum library (only that library) at cone 566
of moment $n=8$. Structured sum rays followed by flag flattening succeed for the hexagon, moment $n=7$
and $C(8,4)$. A local moment $n=8$ construction at vertex 60 has normals forming a cone over a cube
and octahedral vertex figure $(6,12,8)$, and its capped model has vector $(7,18,20,9)$; this is a
local certificate, not a gluing argument.

\paragraph{The Backman--Castillo example.}
Theorem 5.17 of Backman--Castillo concerns a simple seed and its specified truncation basis
\cite{backman}, and we keep that hypothesis. Our finite check of their printed Section 8.4
expression gives $(64,104,42)$ at both $\delta=1/4$ and $1/2$. Exchanging only $\{4,5,6\}$ and
$\{2,7,8\}$ between the two facet sums gives the cosmohedron: the coefficient $-1/(2\delta)$ belongs to the six pentagons $\{0,1,2,3,7,8\}$, and
$-3/(4\delta)$ to the three squares $\{4,5,6\}$.
Writing $T_A^\delta$ for central shallow truncation of Loday's associahedron $L$
\cite{loday} at
$F_A=\bigcap_{i\in A}F_i$, and $h$ for minimum support functions, the checked expression is
\begin{align*}
h_C={}&h_L-\frac1{2\delta}\sum_{i\in\{0,1,2,3,7,8\}}h_{T_i^\delta}
-\frac3{4\delta}\sum_{i\in\{4,5,6\}}h_{T_i^\delta}\\
&+\frac1{4\delta}\sum_{A\in E_1}h_{T_A^\delta}
+\frac1{2\delta}\sum_{A\in E_2}h_{T_A^\delta}
-\frac1{4\delta}\sum_{A\in V}h_{T_A^\delta},
\end{align*}
where concatenation abbreviates unordered index sets,
\begin{align*}
E_1&=\{07,03,02,27,17,13,18,38,28\},\\
E_2&=\{04,47,34,06,26,36,14,57,15,25,58,68\},\\
V&=\{047,034,026,036,147,134,157,257,158,258,268,368\}.
\end{align*}
The facet labels are those of $\sum_{i=1}^4x_i=10$, with inequalities
$x_1,x_2,x_3,x_4\geq1$ (labels 0--3),
$x_1+x_2,x_2+x_3,x_3+x_4\geq3$ (4--6), and
$x_1+x_2+x_3,x_2+x_3+x_4\geq6$ (7--8).
The other terms of their expression are unchanged. A signed support-function identity is read by
moving negative terms across the equality, not by reflecting polytopes. With these facets
exchanged, all 84 flag-cone support functions agree with the source realization and the vector is
$(72,114,44)$, at $\delta=1/4$ and $1/2$. In our reading the printed identity has $\{4,5,6\}$ and $\{2,7,8\}$
interchanged; this concerns the printed example only, not the theorems of \cite{backman}.

The two hexagon models use width-normalized sums of base rays. All 44 directions agree with
these sums, but only 12 agree with primitive sums. In the resulting fixed-generator basis the
supports have exact coefficients and twelve collapse equations $\lambda_v+\lambda_e=0$;
the signs at two vertices differ between the models. Beyond simple bases, the original
libraries fail over the $3,3,5,8$ non-simple base vertices of moment $n=7$, sphere $n=7$,
interior $n=7$ and $C(8,4)$, even with translations. Nearby simple flag seeds express the known
targets, but this reformulation produces no new realization.

\section{Realizations with prescribed affine products}\label{sec:realizations}
This section asks for realizations in which every prescribed product facet
(Section~\ref{sec:structure}) is an affine product.
\paragraph{All-affine realizations.}
In three dimensions a combinatorial product facet is a quadrilateral, and it is an affine product
exactly when it is a parallelogram. The published hexagon realizations are not all-affine. At
parameters matched by an exact affine map, the coordinates of \cite{cosmo} and of
\cite{combinatorics} have the labelled lattice $(72,114,44)$ and exactly 10 parallelograms among
their 24 quadrilaterals; the latter has the same count at $\epsilon=1/4$. In that normal fan
fourteen quadrilaterals have a non-parallel pair of opposite edge directions. Edge directions
depend on the normals alone, so no choice of supports preserving the lattice repairs them. This
agrees with Proposition 5.3 of \cite{combinatorics}, which states that the factorization does not
hold geometrically. These coordinates use the augmented height $10$ of that source's Section 4.1;
with nine unit weights, the first display of its Theorem 4.13 gives $(56,89,35)$ instead. This is
our reading of the conventions, not a correction attributed to the authors.

Moving the normals removes the obstruction. Let $s$ be a planar quadrilateral facet with
neighbouring facets $g_0,g_1,g_2,g_3$ across successive edges. The edge across $g_i$ has
direction $n_s\times n_{g_i}$, so $s$ is a parallelogram if and only if
\begin{equation}\label{eq:zone}
 \det(n_s,n_{g_0},n_{g_2})=\det(n_s,n_{g_1},n_{g_3})=0.
\end{equation}
Read projectively, the normals must satisfy collinearity conditions. Merging conditions that share
two points gives zone lines: 36 for the hexagon, 54 for moment $n=7$. Placing normals one at a
time, each free, on one zone line, or at the intersection of two, makes every
condition~\eqref{eq:zone} hold exactly in rational arithmetic. Supports and vertices then solve a
linear system over $\mathbb Q$, and a linear program inside its null space chooses positive
slacks. This construction is deterministic but not canonical.

The result is an exact rational realization of each of the five three-dimensional lattices in which
every quadrilateral is a parallelogram: 24, 54, 54, 61 and 98 of them, which are all the abstract
products counted in Table~\ref{tab:affine}, including six moment $n=7$ squares beyond the 48
prescribed products. Exact checks give planar facets with every other vertex strictly on one side,
the labelled incidence, and every edge on exactly two facets. These witnesses have large rational
coordinates; integer ones follow below. Independently, for each lattice the determinant equations
have a real-algebraic all-parallelogram root, isolated by an exact rational contraction certificate
in a box of radius $10^{-8}$ (a contraction self-map of a nonempty closed box has a unique fixed
point). Under the product rule recalled in Section~\ref{sec:structure}, the residue of the canonical
form factorizes on every product facet of these realizations.

\paragraph{Chiseled 3-polytopes in general affine position.}
The three-dimensional models share one description. Let $A$ be $k+4$ points spanning $\R^k$ in
general affine position, and suppose that its whole recursive-family poset is the face poset of a
3-polytope; this does not follow from $n-k-1=3$. General affine position allows interior points, and
then the unary divisions of Section~\ref{sec:definitions} occur. Every proper regular subdivision
gives a facet. Refining nonsimplicial cells one at a time gives chains of
families, and a chain of nonempty faces of a 3-polytope has at most three strict steps. So a
proper subdivision has all cells simplicial, one corank-one cell, one corank-two cell, or two
corank-one cells. A face of the secondary polytope whose subdivision has two corank-one cells is a
square, a product of two segments; call it marked. The
chiseled polytope is then the flag truncation of the secondary polytope with, for each marked
face $f$ and vertex $v$ of $f$, the edge between the two flags through $v$ and $f$ contracted.
Indeed, its facets are the families consisting of $A$ and the cells of one proper subdivision $S$,
the cut of the face $S$ of the secondary polytope. Its vertices are the maximal families, and by
the classification above these are built along the complete flags $(v,e,f)$ of the secondary
polytope, refining one cell at each step. For a marked square $f$ the two flags $(v,e_1,f)$ and
$(v,e_2,f)$ refine its two corank-one cells in opposite orders and produce the same family, since
the order of refinement is not recorded; this gives one vertex for each such pair $(v,f)$. A vertex
lies on the cut of $S$ exactly when its family contains the cells of $S$. A 3-polytope's face
lattice is determined by its vertex--facet incidences, so the face lattice is that of the
contracted flag truncation.

Three planar configurations with interior points, the pentagon with one interior point, the
quadrilateral with two and the triangle with three, test this beyond the five models:
\[
\begin{array}{l}
(0,0),(8,0),(11,7),(5,12),(-3,6),(4,5);\\
(0,0),(13,0),(12,11),(0,9),(3,2),(7,5);\\
(0,0),(20,0),(0,20),(2,3),(7,4),(4,11).
\end{array}
\]
Their exact recursive-family posets have $f=(80,130,52)$, $(72,114,44)$ and $(80,130,52)$, over
secondary polytopes $(16,25,11)$, $(14,21,9)$ and $(16,25,11)$. Each graph is planar and
3-connected and its face cycles give the whole face order, so each poset is polytopal by
Steinitz's theorem \cite[Chapter 4]{ziegler}. The labelled contraction description holds exactly on
these and on the five models. The polytope hypothesis cannot be dropped: the configuration
$(0,0),(0,4),(4,0),(1,1),(1,2),(2,1)$ has corank three, but heights $(1,1,1,-1,-1,-1)$ give the
subdivision $1245/0235/345/0134$ with three quadrilateral cells, and refining them one at a time
gives a chain of four strict steps. Its recursive-family poset has 269 families, 80 maximal ones
and 50 facets, with maximal chains of lengths 3 and 4, so it is not a 3-polytope; its secondary
polytope is $(16,24,10)$. It lies outside the hypothesis rather than refuting the description.

\paragraph{Integer all-affine realizations.}
All eight original three-dimensional models have exact integer all-affine realizations.
The maximum absolute vertex coordinates are $10,32,73,188,134$ for the hexagon, moment, sphere
and interior $n=7$, and $C(8,4)$; they are $13,22,45$ for the pentagon with one interior point,
quadrilateral with two, and triangle with three. So the hexagon's 72 vertices lie in
$[-10,10]^3$, and every model needs at most three decimal digits. Independent vertex and plane checks
confirm the incidences, strict sides and parallelograms. The procedure chooses small Gale data and
integer edge lengths; the bounds are neither uniform nor optimal. Figure~\ref{fig:hex} compares the
chiseled and integer all-affine hexagons with the hyperbolic display of the companion paper
\cite{ccb}. The integer coordinates of the five main models are among the viewer's data.

\begin{figure}[htbp]\centering
\includegraphics[width=\linewidth]{figures/viewer_hexagon.pdf}
\caption{The hexagon in its chiseled, integer all-affine and hyperbolic realizations, with the same labelled face vector (72, 114, 44). In the all-affine panel all 24 quadrilateral facets are parallelograms (green); the chiseled coordinates have 4. Each Euclidean panel uses its own affine display map. The Klein-ball picture uses numerical coordinates and shows the prescribed edge angles of the companion paper \cite{ccb}.}\label{fig:hex}
\end{figure}

\paragraph{All-parallelogram criterion and construction from the cut structure.}
The criterion is formulated for a chiseled $3$-polytope in the setting described above:
$k+4$ points in general affine position whose whole recursive-family
poset is the face poset of a $3$-polytope $Q$. There the facets of $Q$ are the cuts $A_v$, $B_e$
and $C_f$ of the vertices, edges and $2$-faces of the secondary polytope $P$, and a face of $P$ is
marked when its subdivision has two corank-one cells; it is then a square. Every edge cut is a
quadrilateral. The cut of an unmarked face with $m$ edges is a $2m$-gon, and that of a marked
square a quadrilateral. A vertex $v$ of $P$ of degree $r$ lying on $s$ marked faces has type
$(r,s)$, and $A_v$ is a $(2r-s)$-gon. So the quadrilateral facets are the edge cuts, the cuts of
marked faces, and the vertex cuts of types $(3,2)$ and $(4,4)$. Write $n_f$,
$a_v$ and $b_e$ for outward normals, read as points of the projective plane.
\begin{candidate}[All-parallelogram criterion]\label{prop:criterion}
Consider a realization of $Q$ in which, for every edge $e=vw$ of $P$ between faces $f$ and $g$,
neither $n_f,n_g$ nor $a_v,a_w$ are opposite normals. So these are two pairs of distinct points of the
projective plane. The realization is all-parallelogram if and only if its normals satisfy:
(B) for every edge $e=vw$ of $P$ between faces $f$ and $g$, $b_e$ lies on the line through $n_f$
and $n_g$ and on the line through $a_v$ and $a_w$;
(P) every marked square $f$ of $P$, with faces $g_1,g_3$ and $g_2,g_4$ across opposite edges, has
$n_f,n_{g_1},n_{g_3}$ collinear and $n_f,n_{g_2},n_{g_4}$ collinear;
(V) at a vertex $v$ of type $(3,2)$, with unmarked face $f$ and neighbours $w_1,w_2,w_3$ along the
edges $e_1=f\cap f_{12}$, $e_2=f_{12}\cap f_{23}$, $e_3=f_{23}\cap f$ ($f_{12}$, $f_{23}$ the marked
faces), $a_v,a_{w_1},a_{w_3}$ are collinear and $a_v,a_{w_2},n_f$ are collinear; at a vertex of type
$(4,4)$ the two pairs of opposite neighbours give two such collinearities.
\end{candidate}
\begin{proof}[Proof candidate]
By \eqref{eq:zone} the condition is a list of collinearities among each quadrilateral's normal and
its pairs of opposite neighbours. For $B_e$ these are (B). Normals of adjacent facets are never
opposite. For the other quadrilaterals, this, the hypothesis and (B) give
$\operatorname{line}(n_f,b_{e_i})=\operatorname{line}(n_f,n_{g_i})$
and $\operatorname{line}(a_v,b_{e_i})=\operatorname{line}(a_v,a_{w_i})$, which turn their conditions into
(P) and (V).
\end{proof}
The edge-cut normals are then forced, $b_e$ being the intersection of the two lines in (B).
Condition (P) holds exactly for the facet normals of the secondary polytope in the
coordinates of Gelfand, Kapranov and Zelevinsky: a marked face is then the Minkowski sum of the
secondary segments of its two circuit cells, by the face description recalled from \cite{gkz},
and so a parallelogram with rational vertices. With the normals fixed, the incidences
are linear equations and the other slacks strict linear inequalities in the vertices and
supports; the solutions form a relatively open cone in a rational subspace, so rational normals
that admit a realization admit a rational one.

A procedure starting from the face lattice alone found exact rational all-parallelogram realizations
of the original eight named models: the five main examples, with $24,54,54,61,98$ parallelograms,
and the three planar configurations with interior points described above, with
$35,24,34$. It recovers the cuts and marked faces by an integer program, constructs a base
realization, places normals satisfying the collinearities, and solves for supports and vertices.
Numerical guidance is followed by exact rational ruler constructions and exact incidence checks.
The same constructor succeeds on all 46 further selected lattices, for 54 named models in 52
isomorphism classes; the last 27 of these start from exact GKZ base vertices (a numerical
initialization had failed on one lattice), ten come from eight-point configurations in $\R^4$, and
all 2,231 of their quadrilaterals are parallelograms. Independent plane checks rebuild every vertex,
verify all incidences and strict non-incidences, and check two facets per edge and Euler's relation.
This completes the selected set, not a classification.

In this construction the normals must meet three positivity requirements in addition to the collinearities:
each $a_v$ lies inside its base normal cone (POS1), each $b_e$ lies in the open arc between the
two incident face normals (POS2), and at every contracted marked corner $a_v$ and $n_f$ lie on
opposite sides of the line through the two edge-cut normals (POS3), which is corner-cone
convexity. Full positivity is nevertheless not sufficient: two normal choices
satisfying every collinearity and all three conditions have infeasible position systems
(below). When the chosen normals form a complete fan with the prescribed cones, the position
system is feasible exactly when positive weights $\lambda_{fg}=\lambda_{gf}$ on the edges satisfy
$\sum_g\lambda_{fg}\,(n_f\times n_g)=0$ around every facet $f$. This is the standard criterion for
such a fan to carry a strictly convex piecewise-linear function, written on the edges: the weight
of an edge is its length divided by $|n_f\times n_g|$. So the question concerns the normals alone,
and a choice of normals that works globally remains open.

For $k\le2$ existence holds nevertheless, by arguments that bypass a global choice of normals.
Here and below, the setting of Proof candidate~\ref{prop:criterion} means the point configurations
described before it, without the hypothesis on opposite normals.
All configurations of five distinct points on a line ($k=1$) have the same
recursive-family poset: for any spacing, every marked subdivision of every subset is regular,
each interior point being a strict breakpoint, a marked point on its lower edge, or unused. One
rational witness with face vector $(44,68,26)$ and thirteen parallelograms realizes it. For six
points in the plane ($k=2$) in the setting of Proof candidate~\ref{prop:criterion}, two cases arise. If at most
two points are interior, a positive stress on the forest of interior vertices lifts every
geometric marked subdivision of every subset, so all are regular and the order type decides the
poset; the ten order types with four, five or six hull vertices each have an exact witness. If
the hull is a triangle, the twenty triple signs and the fifteen pair-line concurrence signs
decide the regular subdivision data. A projective normalization and an exact cover of the
remaining parameter plane, certified by factorization and Sturm sequences, give 46 sign classes,
each with an exact witness, and the polytope hypothesis excludes the degenerate concurrences that
would change the data. For $k=3$ and $k=4$ we exhaust the drawings, subject to the reduction below. The Gale dual of
$k+4$ points in general affine position is a set of $k+4$ totally cyclic rays of rank three; its
triple signs, with the concurrence signs that matter, form a drawing, and equal labelled drawings
give the same recursive-family poset. This reduction rests on five premises whose arguments are not
written out here: the identification of Gale and secondary walls, contraction to proper affine
subsets, the exclusion of relevant zeros, density away from irrelevant ones, and complete-flag
chiseling. Every drawing in the setting of Proof candidate~\ref{prop:criterion} occurs among candidates
listed from its chirotope. For $k=3$, all 340
candidates on 246 chirotopes are decided: 334 are realized by exact rational points and six are
excluded, and each of the 69 lattice classes has an exact all-parallelogram witness. For $k=4$, all
60,122 candidates on 11,174 chirotopes are decided: 57,521 are realized and 2,601 excluded (2,032 by
restriction and 569 by product certificates), and each of the 18,231 lattice classes has an exact
all-parallelogram witness. So, granting those premises, every chiseled 3-polytope with $k\le4$ in the
setting of Proof candidate~\ref{prop:criterion} has an all-parallelogram realization; for $k\ge5$ the
question is open. At $k=5$, a census of nine-point inputs and
a seeded sample of 1,285 of its candidate drawings decide 945: 678 are realized with all
parallelograms, and 267 are excluded because no configuration realizes them. None is a
counterexample; this is partial evidence, and exhaustion at $k=5$ is out of reach.

Random censuses give further evidence. Of 4,840 rational configurations of six points in $\R^2$,
seven in $\R^3$ and eight in $\R^4$, 4,303 are chiseled, in 370 lattice isomorphism classes (319
beyond the earlier selection). Every one of the 370 classes has an exact rational all-parallelogram
realization, 41,940 parallelogram facets in all, and the refutation search of
Section~\ref{sec:census} refutes none of them. An adversarial census of 1,334 draws, including
nine points in $\R^5$, ten in $\R^6$, and near-degenerate and clustered inputs, gave 869 more classes
(803 of them new), each with an exact all-parallelogram realization. In all, 1,174 lattice classes
are realized and none is refuted.

One rule for the vertex normals works on all of them. Place the base in the rational frame of the
construction: the last three GKZ coordinates, whitened by their covariance and rounded to
denominator $10^8$. With $c_f$ the primitive integer outward normal of a base face $f$ in that
frame, put $M=10^6\max_f\lceil|c_f|\rceil$ and let $k_f$ be the nearest integer
to $M/|c_f|$. Take $a_v$ along $\sum_{f\ni v}k_fc_f$, which approximates the sum of the unit normals
of the faces at $v$, except where the facet of $v$ is a quadrilateral; there, and for the edge
normals, the ruler construction above decides. This gives exact all-parallelogram realizations of all
1,174 classes, and an independent check confirms the coverage, every realization and the rule. The
rule depends on the input, not only on the class, and it is finite evidence only.
For the eight points $0,e_1,e_2,e_3,e_4$, $(6/349,300/349,6/349,61/698)$,
$(8/375,52/75,7/125,49/375)$ and $(11/56,4/7,3/70,47/280)$ in $\R^4$, whose lattice is the first of
the positivity examples below, the rule gives normals satisfying all 298 collinearities, (POS1),
and (POS3) at all 124 marked corners, but (POS2) fails at one edge facet. An exact certificate
supported on that facet, with two positive terms, shows that no positive edge weights satisfy the
equilibrium criterion above. Exact rational inequalities extend the failure to every precision
$p\geq10^6$ and to the unrounded rule $a_v\propto\sum_{f\ni v}n_f/\sqrt{n_f^{\mathsf T}Gn_f}$, with $G$
the covariance of the base vertices. The failure belongs to the
frame, not to the input: in the raw frame of the last three GKZ coordinates, without whitening, the
same rule realizes these eight points, with every incidence exact, every non-incidence strict and all
149 quadrilateral facets parallelograms. Applying the rule in the conditioned frame and, where that
fails, in the raw frame therefore realizes all 1,293 census inputs and this one, so this is not a
counterexample. Nor is the two-frame rule universal: for an explicit input of
seven points in $\R^3$, with lattice $f=(128,214,88)$, (POS2) fails in both frames at every
precision $p\geq10^6$, with exact certificates, although other normals realize the same lattice.

The two positivity examples are exact. On the chiseled lattices with $f=(236,416,182)$ and
$f=(244,432,190)$, rational normal choices satisfy all 298 and 300 collinearities and the three
positivity conditions, yet Farkas identities, combining 6 strict and 74 incidence terms and
5 strict and 84 incidence terms, show that no positions realize them. Both lattices have
all-parallelogram realizations with other normals, so these are not counterexamples; they show that
the normal choice must do more than satisfy positivity.

The distinction matters even when the base is fixed. For one selected eight-point input in
$\R^4$, rational normals satisfy all 206 collinearities and (POS1)--(POS2), but violate (POS3)
at one marked corner. An exact positive dependence of one facet normal on three others makes
their position system infeasible: a common vertex forces the same dependence of the supports,
whereas a second vertex would have to be on the dependent facet and strictly inside at least
one of the others. Taking the positive sum contradicts that incidence. The same lattice has an
exact all-parallelogram witness with different normals, so this excludes the fixed choice only.

\paragraph{An integer all-affine octagon.}
The five-dimensional octagon cosmohedron has an exact rational realization with all 762 of its
prescribed nontrivial product facets affine, among 902 facets in total. Reconstructing its 6,704
vertices from the facet planes gives 41,872 exact incidences and 6,005,136 strictly positive
nonincident slacks. On every product facet the labels give the full grid, the edge graph is the
Cartesian product of the factor graphs, the vertices satisfy exact factor additivity, and the
factor affine ranks sum to four. The strict polar-square realization makes none of the 762 affine;
the new realization changes the normals. This exact octagon result is independent of the
every-polygon construction below. An integer version has the same labelled lattice and all 762
affine products, with all 33,520 vertex coordinates integral and of absolute value at most 1,560;
the maximum absolute normal entry is 70 and the maximum absolute support 198,871 in the primitive
integer plane normalization. The bound 1,560 is attained; no optimal height or bound for growing
polygon size is claimed. On four facets of the earlier rational witness, of factor dimensions $1+3$,
$2+2$, $1+1+1+1$ and $1+1+2$, 48 numerical canonical-density comparisons have relative error at most
$7.1\cdot10^{-11}$, while a trapezoid comparison differs by about $5\%$. These are numerical evidence;
the exact affine products support the conditional residue factorization of
Section~\ref{sec:structure} independently of them.

\paragraph{An all-affine nonagon.}
The nonagon cosmohedron has an exact rational realization in dimension six, with
\[
 f=(78408,262728,332664,194616,50550,4278).
\]
All 3,840 prescribed nontrivial product facets, in 23 types, are affine products.
An independent check solves all 78,408 vertices exactly, verifies 647,208 tight
incidences and decides all 334,782,216 non-incident slacks as strictly positive, using a rigorous
floating-point error bound with exact fallback (never needed here). On every product facet the
labels fill the entire Cartesian grid, the edge
graph is the Cartesian product of the factor graphs, the coordinates are exactly additive,
and the factor ranks sum to five.

The explicit recipe starts from doubled-area GKZ coordinates of the parabola points
$p_i=(i,i^2)$, $0\leq i\leq8$. It uses the tangent metric $K_{ij}=-\lvert i-j\rvert$, which is
positive on the relevant subspace (from here on $K$ denotes this metric, not the kernel basis of the
polar-square rule), and span normals from the whole circumcentre to the
circumcentres of dissection faces. For a dissection $F$, the support on its unscaled
span ray is
\[
 h_F=T^9-\sum_{C\in F}T^{\#C},\qquad T=100>1419/32.
\]
Here $1419/32$ is an exact sufficient wall bound, not an optimal parameter. Rescaling a
normal requires the same rescaling of its support. The recipe uses no search.

\paragraph{Every polygon.}
The construction extends to every polygon size $n\geq4$, with increasing rational parabola
parameters and a sufficiently large rational $T$ depending on the polygon: the result is a rational
$(n-3)$-dimensional cosmohedron with every prescribed facet product affine. This concerns a chosen
parabola realization, not arbitrary coordinates of a convex polygon; the triangle is a point. The
parameter cannot be fixed: for the cell family $(0,1,2,3,N)$, $T=100$ first gives a negative bend at
$N=19$, inside a 20-gon (the first failure in that family, not necessarily over all walls).

The argument, a proof candidate, is given in full in
Appendix~\ref{every-polygon-affine-products-a-proof-candidate}, which opens with its outline. In
brief: the metric $K_{ij}=-\lvert t_i-t_j\rvert$ is positive on zero-sum vectors, and the tangent
spaces of the cells of a dissection are orthogonal for it; the vectors attached to the splits of a
maximal binary hierarchy form an orthogonal basis, which gives an explicit vertex for each hierarchy;
the split coefficients are positive for $T>2$, and every wall polynomial has positive leading
coefficient, so a sufficiently large $T$ makes the support function strictly convex with the hierarchy
cones as its maximal linearity cones; and on each facet the contributions of its cells and of its
frontier lie in orthogonal direction spaces, which makes the facet an affine Cartesian product.
The full argument, as six lemmas with explicit centre formulas, the wall coefficients and an
explicit sufficient $T$, is in Appendix~\ref{every-polygon-affine-products-a-proof-candidate}. The
written version recalls three facts: triangulations of a polygon are connected by flips, the
associahedron is simple, and the polygon cosmohedron theorem \cite{combinatorics} identifies the
full face lattice from the vertex--facet incidence. All six lemmas are also checked in Lean for every
polygon size, with flip connectivity and the simplicity and tangent cones of the associahedron
proved there rather than recalled (Section~\ref{sec:computations}); the Lean statements were matched
to the written lemmas by reading, and calling the polytope the cosmohedron still uses the theorem of
\cite{combinatorics}. The exact nonagon check and finite cosphericity tests for $n=6,\ldots,10$ are
independent of the general argument.

\paragraph{Precedents for geometric factorization.}
For equally spaced parameters the cosphericity step is classical. Ceballos--Ziegler
\cite[Theorem 3.1]{ceballosziegler} attribute the parabola case to Reiner--Ziegler
\cite{reinerziegler}. Their cumulative coordinates have Gram matrix $G_{ij}=\min(i,j)$.
On zero-sum vectors, $K$ for $t_i=a+hi$, $h>0$, induces $2hG$, so the tangent metrics agree up to
scale. We cite the 1994 theorem through the 2011 source and claim no new equal-spacing result.

ABHY's kinematic associahedron \cite[Section 4 and equation (4.1)]{abhy} supplies the
geometric facet-factorization precedent, with matching non-adjacent constants. Its explicit
coordinate identification is interpreted here as affine; that is our reading of the map.
For the cosmohedron, \cite[Section 6]{combinatorics} asks for a realization with geometric facet
factorization; the octagon and nonagon give exact answers, and the construction above a general one.
Algebraic product boundaries of binary geometries \cite[equation (4)]{binary} and function-level
wavefunction factorization for cosmological polytopes \cite[Section 2.5]{cosmological} are distinct
notions. On affine-product facets, canonical-form residues factor by the recalled product rule with
compatible orientations.

\paragraph{All-affine $P(3,6)$.}
Changing the normals gives an exact rational realization of the same labelled D1 lattice in
which all 39 prescribed products are affine, against 25 in the compact model. Independent
checks confirm the incidences, strict sides, all 1,168 two-faces in exactly two facets, and
additivity on every rectangle of the prescribed factor grids. All 168 combinatorial prisms are
affine along some axis. Of 37 cubes, 33 are parallelepipeds; the other four are a quadrilateral
times a segment along one axis, not products of three intervals.
An integer version has 800 vertices with all 3,200 coordinates integral and maximum absolute
coordinate 48,820. With its integer facet normals it has 3,544 tight incidences and 178,856
positive non-incident slacks, with minimum 72, and retains all 39 prescribed affine products and all
168 affine prisms. Figure~\ref{fig:p36} compares the compact and integer all-affine models; the
exact coordinates of both are among the viewer's data.

\paragraph{Four-dimensional nonexistence.}
The $P(3,6)$ chiseling admits an all-affine realization, described above. The three spatial eight-point examples behave differently.
\begin{candidate}[No convex all-affine realization for the three eight-point targets]\label{prop:noaffine}
For each specified moment, sphere and interior $n=8$ lattice, there is no full-dimensional
convex realization in $\R^4$ in which every required product facet is affine with its specified
factors. This allows all facet normals to vary and includes parallel boundary cases.
\end{candidate}
For moment the requirement is the 558 prescribed products. For sphere and interior it is the
analogous list of 516 and 765 products: edge prisms along vertex caps, hexagon prisms along
base-facet caps, square facets as parallelepipeds, and cuts of hexagonal-prism base facets along
their hexagon caps. No additional base-cube product is required. The target face lattice is
fixed exactly; collapsed or nonconvex solutions of product equations are outside this statement.

\begin{proof}[Proof candidate, with exact finite premises]
Write $n_F$ for an outward facet normal, $z_v$ for a vertex-cut normal, and $\ell_i$ for the
normal of the facet over the seven-point cell ``all but $i$''. First, required product identities
exclude the antiparallel pairs needed below. If facets $A,B$ had antiparallel normals, an affine
slack $u$ at $A$ would be zero on $A$, equal to some $\beta>0$ on $B$, and between these values
on the polytope. For target vertices $a\in A$, $b\in B$, $c\notin A$, $d\notin B$, the forced
identity $x_d-x_c=x_b-x_a$ would give
\[
 u(c)+(\beta-u(d))=0,
\]
although both summands are strictly positive. Exact translated-edge certificates cover the
needed endpoint-cap and opposite-edge pairs: 92 of the 302 certified moment pairs, and 48
pairs each for sphere and interior.

Zone identities identify the rung directions of edge prisms in each circuit class. The six
alternating rung edges of a convex 12-gon cap cannot all be parallel, so caps in a common
six-point class $C$ share a direction plane $D_C$. Put $N_C=D_C^\perp$; exact cap identities
give $\operatorname{span}(\ell_a,\ell_b)\subseteq N_C$ for $\{a,b\}=\{0,\ldots,7\}\setminus C$.
For a cap in facets $Q,T$, one also has $N_C=\operatorname{span}(n_Q,n_T)$, since $Q,T$ meet.

For each vertical base edge $E=vw$ of a hexagonal-prism base facet $T$, its affine prism and
the nonparallel endpoint normals give $n_E\in L_E=\operatorname{span}(z_v,z_w)$.
With $Q$ the hexagon cap at $v$, $z_v\notin N_C$: it annihilates the rung of $Q$, whereas the only such normal line in
$N_C$ is that of $n_Q$, and the distinct intersecting facets $v,Q$ cannot have parallel normals.
The non-flag edge on $v,E,Q,T$ has normal rank at most three, forcing $L_E\cap N_C$ to be
one nonzero line. In a vertical square cut $S$, the cube axes make
$W_S=\operatorname{span}(n_S,n_E,n_H)$ three-dimensional, for adjacent edges $E,H$ from
different opposite pairs, and exclude $n_T$ from $W_S$. The corner-edge ranks put the endpoint
normals in $W_S$. Hence adjacent vertical edges have the same line $W_S\cap N_C$; the six-edge
cycle gives a single apex line $X_T$.

Two such facets sharing a vertical square have the same apex line. Indeed, their two shared
planes $L_E,L_{E'}$ must be distinct: if both were a two-plane $U$, the certified nonparallel
opposite-edge pair would put $n_S$ in $U$, and a horizontal edge prism would put $n_H$ in $U$,
contradicting the cube's rank-three statement. The two distinct planes can share only one line.

For the first moment binding group this gives a nonzero line in
$N_{23},N_{03},N_{01}$, where subscripts now denote the complementary pair.
Exact identities exclude parallel pairs $03,13,02$. If $N_{01}=N_{03}$, the same plane also
equals $N_{13}$; conditional identities then place four facet normals in that plane, with
one facet meeting all three others. This is impossible: projection along the orthogonal
complement of a normal two-plane maps each such facet to a supporting face of a convex polygon.
Its image has dimension at least $3-2=1$, so is an edge; distinct facets give distinct edges.
Intersecting facets give intersecting image edges, but a polygon edge meets only two other edges. The same argument excludes $N_{23}=N_{03}$.
Thus their intersections with $N_{03}$ are the distinct lines
$\operatorname{span}(\ell_0)$ and $\operatorname{span}(\ell_3)$, a contradiction.
This uses the cap planes themselves, so also covers parallel endpoint pairs $01$ or $23$.

For sphere, exact conditional-star and parallel-pair identities exclude rank at most two for
triples $356,456$. Its binding group would give a nonzero line in $N_{56},N_{36},N_{45}$;
the first two intersect in $\operatorname{span}(\ell_6)$, which misses the third.
For interior the excluded triples are $023,036$, and the corresponding three planes are
$N_{36},N_{03},N_{02}$; the first two intersect in $\operatorname{span}(\ell_3)$, which misses
the third. All used identities, product axes, incidences and shared-square links have exact
finite certificates; the convex and linear-algebra implications joining them are the written
argument above, not a conclusion from unsuccessful searches. One binding group of the moment case is
worked, with its certificates, in Appendix~\ref{app:moment}.
\end{proof}
The certificates for all three inputs and their checker accompany the paper. The general lemmas of
the argument (the antiparallel exclusion, cap planes, apex lines, the polygon-shadow lemma and the
closing rank step), together with the 48 translated-edge identities of the worked moment group, are
also checked in Lean; the passage from the labelled lattices to those lemmas is not formalized.

\paragraph{The eight-point classes.}
The same mechanisms, with two more elementary tools, decide most eight-point lattices. If
several facet normals lie in a common two-plane $W$, projecting along $W^\perp$ sends those
facets to edges of a convex polygon, and intersecting facets to adjacent edges; a facet meeting
three others therefore excludes the common plane. Subspaces spanned by certified independent
normals can be merged and intersected exactly, and the normals at a vertex must span $\R^4$.
Three further facts decide six more classes. If the normals of some facets span at most a
three-space, the ridges among those facets form a planar graph, because they become edges of a
section of the polar polytope through the origin. Four facets at a vertex, three of which meet
the fourth in ridges, have independent normals. A three-space containing the three normals at an
edge annihilates the edge direction, so every normal in it is tangent to that edge, which feeds
new tangencies back into the product identities.
Among the 292 lattice classes of eight-point configurations in $\R^3$ (Section~\ref{sec:open}),
217 have no all-affine realization with the prescribed products: 136 by a cap path through the
common apex line, 21 by a polygon-shadow star, 56 by rank below four at a vertex, two by an
incident rank-two triple and two by a subdivided $K_{3,3}$ among ridges whose normals span a
three-space. Each exclusion is a written argument on exact finite premises. An independent
re-implementation of the prescribed product rows reproduces the moment premises (558 products, 302
translated-edge identities), and the certificates for all 217 exclusions, which accompany the paper,
pass its checker. Forty of the excluded classes (a seeded sample of 22 of the first 211, the classes
of the moment and sphere lattices of Proof candidate~\ref{prop:noaffine}, ten more, and the six later
ones) were also checked by the checker of the original search, and the two planarity contradictions
were rechecked separately from the lattices. A Lean formalization of these exclusions proves 60 of
its 65 statements; the five still open are the complete exclusions of five classes.

Four classes, each with $f=(1600,3696,2720,624)$, have exact rational realizations in $\R^4$
with every prescribed product facet affine: every incidence holds exactly, all 990,304
non-incidences are strict, and every product relation holds on the 480 prescribed products and on the
eight base cubes. An edge-ray check at every vertex gives the full face lattice. The configurations, lattices and facet
planes of all four accompany the paper with a checker. The remaining 71 classes are undecided.

The earlier span exclusion and necessary degeneracy remain useful intermediate statements.
For vertex-cut normals $N_v=\pm(My_v-m)$ over a base normally equivalent to the GKZ fan,
the non-flag edge argument requires $Md_T\in\operatorname{span}(N_T,N_U)$.
The constraint matrices have sizes $48\times16$, $48\times16$, $60\times16$ and exact rank 16,
forcing $M=0$, incompatible with nondegenerate prisms; the rank computation is exact.
Writing $r_{abc}=\operatorname{rank}\{\ell_a,\ell_b,\ell_c\}$, the earlier free-normal argument
requires $(r_{013}\leq2\text{ or }r_{023}\leq2)$ and
$(r_{457}\leq2\text{ or }r_{467}\leq2)$ for moment, $r_{356}\leq2$ or $r_{456}\leq2$ for sphere,
and $r_{023}\leq2$ or $r_{036}\leq2$ for interior. Every listed GKZ triple has rank three;
Proof candidate~\ref{prop:noaffine} closes the degenerate alternatives too. Earlier numerical searches
(eight moment runs, four each for sphere and interior) never passed the necessary-system screen;
their best objectives, approximately $0.05236$, $0.05431$ and $0.26869$, with negative cone margins,
play no role in the argument.

\section{An application: flows and Fisher tracks}\label{sec:flows}
This section applies the nestings to flows through a triangulated point set; nothing earlier in the
paper depends on it.
There are three different constructions: multiscale heights describe nestings, straight height
segments cross the secondary fan, and Fisher tracks travel through the triangulated point-set hull.
Exact multiscale checks give 84 flags onto 72 hexagon nestings and 156 onto 120 moment $n=7$
nestings, with 12 and 36 doubleton fibres; restriction to two levels misses 60 and 84 nestings.
These are discrete flag counts, not counts of real height tuples.

A straight height path need not minimize flips. Among the specified 1,000-segment samples,
806, 906 and 812 paths are geodesics for hexagon, moment $n=7$ and $C(8,4)$. Exact witnesses
have lengths $3,4,4$ with endpoint graph distances $2,2,3$. The samples include same-chamber
segments and support no universal frequency. Shadow paths on the chiseled models depend on the
realization: changing normals changes $41,256,228$ of 500 common nesting sequences, while the compact
hexagon, whose normals agree with the original, agrees on all 500. For generic paths, realizations
with the same labelled normal fan give the same sequence, by an elementary argument.

\paragraph{Local Fisher calculation.}
In barycentric coordinates $\lambda_i$, with positive face weights and signed coefficients
$c_i$ (positive at entries, negative at exits), put $S=\sum_i c_i$. On the tangent hyperplane
$\sum_i d\lambda_i=0$, the Fisher metric of Rao \cite{rao} and the potential give
\begin{equation}\label{eq:fisher}
 g=\sum_i\frac{d\lambda_i^2}{\lambda_i},\qquad
 \Psi=\sum_i c_i\log\lambda_i,\qquad
 \operatorname{grad}_g\Psi=c-S\lambda.
\end{equation}
Indeed the displayed vector sums to zero, and pairing it with a tangent vector yields $d\Psi$.
In Cartesian coordinates the trajectories are straight through
$\sum_i c_iv_i/S$ when $S\neq0$, and parallel when $S=0$. The mixed signs put that point
outside the simplex. The first exit minimizes $\lambda_i/(-c_i)$ among negative coefficients.
This is the planar case of the gradient formula and exit rule proved for tetrahedra in the companion
preprint \cite{ltc} (Lemma 6.1 and Proposition 6.2 there).

In a polygon triangulation, orient the dual tree away from the chosen hull edge. Each triangle
has one entry edge, and its two outgoing catchments have the corresponding exit-weight shares.
The inverse endpoint formula, for entry edge opposite $a$, is
$\mu_s\propto w_a p_s+w_s p_a$ for $s$ on that edge. It agrees across the two exit edges, and
composition along the tree gives a homeomorphism from the closed source edge to the remaining
closed polygon-boundary arc. This is an endpoint extension; we do not assert that the logarithmic
ODE is defined on every seam. The argument is the planar counterpart of the results of \cite{ltc}
for tilings by tetrahedra: the catchment shares (Corollary 6.3 there, ``catchments and shares''),
the catchments across a tiling and their endpoint homeomorphism (Proposition 6.4, ``catchments
across a tiling'') and the catchment fibration (Proposition 6.6, ``the catchment fibration''). Those
results, like the arguments here, await external review.

\begin{figure}[htbp]\centering
\includegraphics[width=\linewidth]{figures/viewer_fisher.pdf}
\caption{Fisher tracks for the stored nestings at vertices 6 and 52 of the hexagon model, with the same fan triangulation and source edge 0--1, at $\epsilon$ = 1/2. The viewer weights a diagonal by $\epsilon$ raised to one plus its split-cell depth. Source intervals and their exit edges share colours. Each triangle is mapped barycentrically to a regular display hexagon; the original point configuration is not regular. The tracks are drawn numerically.}\label{fig:fisher}
\end{figure}

All 14 triangulations and all six source edges pass the stated exact map checks; all 126
flip/source pairs change their endpoint map. With the shared-diagonal depth convention,
$\epsilon=1/2$ separates every nesting above a fixed leaf triangulation, for each source
separately. Ordinary limits as $\epsilon\to0$ give only 50 patterns among the 72 nestings;
recording both the vanishing order and the leading coefficient of each catchment restores
separation. This is an encoding convention, not a canonical choice of weights.

In the moment $n=7$ configuration only one of 25 triangulations has a dual tree.
The fixed sweep direction $(1,17,101)$ gives acyclic multi-entry transport for all 25;
exact checks give no re-entry and 582 itinerary cells partitioning volume. The source is the union
of seven inflow hull faces (a single face is not onto). Replacing each checked tetrahedral entry
disk by its exit disk gives the closed endpoint homeomorphism onto the union of three outflow faces;
this does not cover arbitrary acyclic sign assignments. For all 25 recorded sweeps this
homeomorphism is also checked in Lean (Section~\ref{sec:computations}).

\paragraph{Tropical limits of the tracks.}
Return to a polygon triangulation with weights $\epsilon^{a(e)}$, where $a=0$ on hull edges and
$a=1+\text{depth}$ on a diagonal, the depth being that of the cell it splits. Every catchment
length is then a positive rational function of $\epsilon$ with explicit order and leading
coefficient. Fix a source edge $s$ and a terminal hull edge $t$ with endpoints $u,v$, and let $B$
be the product of the local inverse matrices along the dual-tree route from $s$ to $t$. Its
column sums at $u$ and $v$ are polynomials $P_u=m_u\epsilon^{k_u}+\cdots$ and
$P_v=m_v\epsilon^{k_v}+\cdots$ with nonnegative integer coefficients. Each local determinant is
the entry weight times the chosen exit weight, so the absolute value of $\det B$ is $\epsilon^D$,
where $D$ is twice the sum of $a(e)$ over the interior edges of the route. Hence
\begin{equation}\label{eq:order}
 L_{s,t}=\frac{\epsilon^D}{P_uP_v},\qquad
 \operatorname{ord}L_{s,t}=D-k_u-k_v,\qquad
 \operatorname{lead}L_{s,t}=\frac1{m_um_v}.
\end{equation}
The exponents $k$ and counts $m$ are the minimum route costs and their multiplicities in the
min-plus product of the local matrices, so the orders are piecewise linear, not linear, in the
depths. The formula agrees with an independent backward computation on all 432
hexagon and 4,508 planar heptagon source vectors, that is, 2,160 and 27,048 catchments. At
$\epsilon=1/2$ each source alone separates all 72 hexagon and all 644 heptagon nestings. With
catchments labelled by source and terminal edge, the $72\times30$ hexagon order matrix has rank 18.

\paragraph{Catchments as Ptolemy ratios.}
Seed $\lambda_e=w_e$ on every edge of the triangulation, hull edges included, put $\lambda_{xx}=0$,
and extend to all chords by Ptolemy's relation. The $\lambda_{xy}$ are then positive
Pl\"ucker coordinates of $\operatorname{Gr}(2,n)$. Let the source be the hull edge $(a,b)$ and the
target the hull edge $(u,v)$, each listed in left-right order along the route, and let $W$ be the
product of the crossed weights. The route product $B$ above satisfies
\[
 B/W=\begin{pmatrix}\lambda_{bu}&\lambda_{bv}\\ \lambda_{au}&\lambda_{av}\end{pmatrix},
\]
the boundary for the vertex $x$ sits at $\beta_x=\lambda_{ax}/(\lambda_{ax}+\lambda_{bx})$ on the
source, and the catchment length of equation~\eqref{eq:order} is
\[
 L_{s,t}=\frac{\lambda_s\lambda_t}{(\lambda_{au}+\lambda_{bu})(\lambda_{av}+\lambda_{bv})}.
\]
So catchment shares are ratios of $\lambda$-lengths, which accounts for their positivity. This is
the type~A case, at coefficients $y=1$, of the matrix formula of Musiker and Williams
\cite[Theorem~4.11 and Proposition~4.12]{mw}, specialized by developing vectors across the
triangles of the route. It holds as an exact
identity on each of the 2,184 hexagon and heptagon routes, agrees with an independent computation
with random rational weights on every hexagon and heptagon triangulation, and reproduces the
order and leading coefficient of equation~\eqref{eq:order} on all 29,208 catchment records of the
716 nestings.

The ordinary limit is read off the same data. A catchment survives exactly when its order is
zero, and its limiting length is then its leading coefficient. On the open branch of a surviving
catchment the limiting branch map is the constant $1$ or $0$ when $k_u<k_v$ or $k_u>k_v$, and is
the projective map with ratio $m_u/m_v$ when $k_u=k_v$. The closed branch is different. For every
$\epsilon$ it carries the two endpoints of a noncollapsed catchment to the two endpoints of the
terminal edge, so the endpoint values stay distinct and the limit of the closed maps is not
constant; the model $f_\epsilon(x)=\epsilon x/(1-x+\epsilon x)$ tends to $0$ for $x<1$ while
$f_\epsilon(1)=1$. The collision rule compares the limiting breakpoints and the limiting branch
maps on the open branches. Two nestings over one triangulation collide exactly when these agree
for every source; comparing orders alone is not the rule. This accounts for
the hexagon's 42 colliding pairs and 50 patterns. The 644 planar heptagon nestings match the
vertex count of the four-dimensional cosmohedron in \cite[Table 1]{combinatorics}; they are a
different object from the moment $n=7$ model. For them the rule predicts 294 patterns
and 1,190 colliding pairs: eight patterns over each of the 28 triangulations whose dual tree is a
path, and five over each of the 14 branched ones. An independent computation confirms both counts.
The counts do not depend on the endpoint values: with them included among the compared data,
they are the same, 50 and 294, and forgetting the triangulation they are 44 and 231.

The patterns are not always cut out by faces of the cosmohedron. Take its facets to be the nonempty
dissections of the polygon, a nesting lying on a facet when it contains every cell of the
dissection. Over the hexagon each of the 50 classes of colliding nestings is then the vertex set
of a face. Over the heptagon 84 of the 294 classes are not: all 70 classes of size three and all
14 of size twelve. The preimage of a vertex under an affine projection is a face, so the
heptagon limit is not the vertex partition of an affine projection of the cosmohedron that sends
the classes to distinct vertices.

The tropical data remember the nesting, but not linearly. No affine projection of the nine depth
coordinates, and none of the 30 labelled order coordinates, realizes the nesting-labelled hexagon
lattice. Exact positive affine identities among order vectors across a target facet exclude the
order projections, and an exterior-power Farkas certificate excludes the depth projections;
relabellings of the nestings are not covered. Decoding the split hierarchy from the depths and
applying the Loday-plus-cell-size coordinates of \cite[Proposition 4.8 and Remark 4.9]{combinatorics}
gives the exact labelled lattice. That is their construction, specialized, and not a new
realization.

Nor is the limit a function of the tropical point alone. On the heptagon triangulation with
triangles $012$, $023$, $035$, $056$, $345$, take $\lambda_{02}=\epsilon^2$, $\lambda_{03}=\epsilon$,
$\lambda_{05}=c\,\epsilon^3$ and $\lambda_{35}=\epsilon^2$ with $c>0$. Positivity fixes the order of
every $\lambda$-length independently of $c$, yet the catchments of the source edge $23$ on the
targets $45$ and $56$ tend to $1/(1+c)$ and $c/(1+c)$; at $c=1,2,3,5/2$ these are $(1/2,1/2)$,
$(1/3,2/3)$, $(1/4,3/4)$ and $(2/7,5/7)$. The limit depends on the orders together with the leading
coefficients. Nor are the classes convex in $\operatorname{Trop}^+\operatorname{Gr}(2,n)$. Over the
hexagon, 36 pairs of nestings, each pair over one triangulation and in one of 8 of the 50 classes,
have order vectors whose sum violates a positive tropical Pl\"ucker relation; for one pair
$v_{03}+v_{25}=-1$ while $v_{02}+v_{35}=v_{05}+v_{23}=0$. Their midpoints lie outside
$\operatorname{Trop}^+\operatorname{Gr}(2,6)$, so no convex subset of it contains the tropical points
of such a class.

\paragraph{Heights behind the weights.}
For a triangulation $T$ of a convex polygon, choose for each diagonal $e$ an affine form $\ell_e$
vanishing on it, and put $H_e=\max(0,\ell_e)$. The classes of the $H_e$ form a basis of the
$T$-piecewise-affine functions modulo affine ones, and $h=\sum_ew_eH_e$ with all $w_e>0$ is convex,
has normalized bending $w_e$ across $e$, and induces $T$. Taking $w_e=\epsilon^{1+\operatorname{depth}(C_e)}$
gives
\[
 h(\epsilon)=\sum_{k\geq1}\epsilon^kh_k,\qquad h_k=\sum_{\operatorname{depth}(C_e)=k-1}H_e .
\]
The multiscale procedure applied to $h_1,h_2,\ldots$ recovers the nesting, refining all cells of
one depth together. So the track weights are the normalized bending coefficients of an explicit
multiscale height. The correspondence depends on the hinge normalization and recovers no complete
flag, which would order sibling refinements. Exact checks pass on all 72 hexagon and 644 heptagon
nestings.

The limiting catchments have a compactification $K_n$, by the weighted observables $L\rho$ and
$L(1-\rho)$ of each catchment and its branch ratio $\rho$, which is the subject of the companion
paper \cite{ckn}.

\section{Computations and data}\label{sec:computations}
This section says how the exact computations were checked, which data accompany the paper, and which
arguments are also checked in Lean.

\paragraph{Checks.}
The rational constructions were checked by exact vertex--facet slacks and labelled face-lattice
comparisons. The eight-point and octagon computations also use rational hull checks, and the moment
$n=9$ construction uses exact closure, integer slacks and Normaliz enumeration. Where an independent
check decides signs in floating point, it uses a proved error bound away from zero and an exact
integer decision near zero, never a tolerance alone. The strict moment $n=9$ witness has three
separate exact checks: such a floating-point pass, an integer slack computation and a Normaliz hull
check. The sphere and interior nine-point witnesses have integer slack checks, exact hull enumeration
and independent incidence and sign checks over all 208,452,576 and 614,441,504 non-incident pairs;
no pair needed the exact fallback. Every all-affine realization was rebuilt from its facet planes by
an independent exact check; for the octagon and its integer version this covers every incidence,
non-incidence and prescribed product. The eight small integer three-dimensional witnesses and the
integer $P(3,6)$ witness have exact incidence and product checks, with integrality and coordinate
heights measured separately. The tropical counts were checked by an independent backward
computation, and the hyperbolic checks are described in the companion paper \cite{ccb}.

\paragraph{Data accompanying the paper.}
Two folders accompany the paper. The first holds certificates with their checkers, which use exact
rational arithmetic and read only the certificate and the labelled lattice:
\begin{itemize}
\item the $C(9,4)$ propagation trace (Section~\ref{sec:localglobal}, Appendix~\ref{app:c94}), with a
program that rebuilds the labelled lattice from the nine points and checks the trace's labels against it;
\item the worked binding groups of the moment, sphere and interior eight-point exclusions
(Proof candidate~\ref{prop:noaffine}, Appendix~\ref{app:moment});
\item certificates for all 217 excluded eight-point classes, and the four realized classes with
their lattices and facet planes (Section~\ref{sec:realizations});
\item the lattice and certificate for the real corank-four realization (Appendix~\ref{app:real});
its checker also needs NumPy, SciPy and python-flint, the others only the Python standard library.
\end{itemize}
The second is the viewer, whose data are the exact chiseled and integer all-affine coordinates of
the five three-dimensional models and of $P(3,6)$, with the point configurations; the viewer rechecks
every incidence in exact arithmetic before drawing. The data behind the other exact computations are
not included with this version: among them the octagon and nonagon realizations, the strict-rule
witnesses with eight and nine points, the three planar integer models with interior points, the 28
rational corank-four realizations, the $C(10,5)$ trace, the witnesses for $k=3,4$ and the censuses.
These results cannot be replayed from the material accompanying this version: the paper reports
the outcomes of the checks described above, and a reader cannot rerun them.

\paragraph{Lean.}
Several arguments are also checked in the Lean~4 proof assistant with Mathlib, on Lean version 4.36.
\begin{itemize}
\item \emph{$C(9,4)$} (Section~\ref{sec:localglobal}). Let $V$ be a finite-dimensional real vector
space and $B\subseteq V$ any subset. There are no 49 pairwise distinct extreme points of $B$ and 58
pairwise distinct affine subspaces of $V$, each of dimension three, such that a point lies on a
subspace exactly when the trace lists the vertex on the facet
(\texttt{Chiseled.\allowbreak L3.\allowbreak no\_\allowbreak geometric\_\allowbreak incidence\_\allowbreak model}).
When $V=\R^4$ the subspaces are hyperplanes, and in any $V$ the affine hulls of the facets of a convex
4-polytope are such subspaces; neither convexity of $B$ nor that the subspaces support $B$ is
assumed. The dimension three of the subspaces
cannot be relaxed to hyperplanes in a larger space: with the 49 points the standard basis vectors of
$\R^{49}$ and, for each facet, the hyperplane $\sum_i a_ix_i=0$ with $a_i>0$ exactly for the
vertices off that facet, every incidence and non-incidence holds, every hyperplane supports the
simplex, and the 58 hyperplanes can be chosen pairwise distinct, since the 58 facets have 30 distinct
vertex sets and each misses at least 35 vertices. That the 49 and 58 families are vertices and facets
of the full lattice is an exact computation outside Lean.
\item \emph{Eight points in $\R^4$} (Proof candidate~\ref{prop:noaffine}). The general lemmas of the
argument and the 48 translated-edge identities of the worked moment group; for the 217 class
exclusions, 60 of 65 statements, the five open ones being complete class exclusions.
\item \emph{Every polygon} (Appendix~\ref{every-polygon-affine-products-a-proof-candidate}). All six
lemmas, for every strictly increasing parameter sequence, with flip connectivity and the simplicity
and tangent cones of the associahedron proved rather than recalled.
\item \emph{Fisher tracks} (Section~\ref{sec:flows}). For each of the 25 recorded moment $n=7$ sweeps,
with their 175 tetrahedral replacements, a homeomorphism from the union of the seven inflow faces onto
the union of the three outflow faces that agrees on each tetrahedron with the endpoint map, with entry
coefficients $+1$, exit coefficients $-1$ and the first exit at the minimum exit coordinate; the
validity of each replacement (disk fronts, links and boundaries) is checked in the kernel
(\texttt{Chiseled.\allowbreak L9.\allowbreak moment7\_\allowbreak endpoint\_\allowbreak homeomorphism}).
Also the composition along the dual tree for an abstract rooted ordered tree of triangles with
positive weights, and the limit and collision statements for labelled catchment patterns; the passage
from a polygon triangulation, or from a nesting, to those inputs is not formalized.
\end{itemize}
In each case the Lean statements were matched to the written ones by reading. The Lean source is not
yet in a public repository; it accompanies the paper's artifacts.

\paragraph{Figures.}
All nine figures are rendered by the viewer's pipeline after exact incidence and caption-count checks.
Pixels and display transforms are numerical, and the figures illustrate the results without
establishing them. The planar counterexample uses a custom layout with the viewer's drawing
primitives.

\section{Open questions}\label{sec:open}
\paragraph{Positivity.}
For the strict polar-square rule we conjecture the following. Let $A\subset\R^3$ be a rational
configuration in general affine position whose regular-Matryoshka poset, with the empty face
adjoined, is a graded lattice of dimension $d=n-4$ with all height-two intervals diamonds, and such
that each intended vertex restriction of the square kernel has rank $d$. Then some rational $U$ gives
$N=KU$ for which $N_fx\leq1$ is bounded, has that labelled face lattice, and has strictly positive
non-incident slacks. This is a conjecture in a specified geometric class, not a criterion for
arbitrary posets; the spatial counterexamples of Sections~\ref{sec:localglobal} and~\ref{sec:census} fail its hypotheses.
The specified moment, sphere and interior configurations with eight and nine points satisfy it
(Section~\ref{sec:rule}). Since $K$ is a basis of the square relations, which are
combinatorial, strict-rule realizability depends only on the lattice, so the unit of evidence is
the isomorphism class. A census of 422 rational eight-point configurations in $\R^3$ in general
affine position, from sixteen generators (random integer points, perturbed moment curves, spheres,
paraboloids, tetrahedra with interior points, near-flat and two-scale sets, among others), has 420
meeting the hypotheses (the other two fail already on a seven-point sub-configuration). They fall
into 292 lattice classes, and every class has an exact strict-rule realization, with exact minimum
non-incident slacks between about $4.6\times10^{-9}$ and $4.9\times10^{-4}$. At $n=9$, 35
configurations, all meeting the hypotheses and in distinct lattice classes, with 27,392 to 46,480
vertices, all have exact strict-rule realizations: every incidence is exact and every non-incident
slack positive, the smallest about $5\times10^{-14}$. That the intended facets are all the facets
of the hull follows from the diamond property and the connectivity of the flag graph of a convex
polytope; Normaliz confirms it independently on the thinnest witness. No counterexample was found;
the samples are evidence, not a measure.

\paragraph{Polytopality.}
Neither the local definition nor regular histories give polytopal posets in general
(Sections~\ref{sec:localglobal} and~\ref{sec:census}). Which poset, if any, should replace them, and on what domain do the
relative nested-set and flag formulas hold? On the Grassmannian side, a replacement for the failed
nested-set and hook-length descriptions should explain why the flag map survives and why finest-cell
compatibility works where every-section compatibility does not.

\paragraph{All-affine realizations.}
In dimension three, existence is open for $k\ge5$, and for $k=3,4$ it rests on the five premises of
the reduction to drawings (Section~\ref{sec:realizations}); the constructor covers all selected
lattices and censuses of 1,174 chiseled classes found a realization for every class. But full
positivity of a normal choice is not sufficient, and a global choice of normals that always makes the
position system feasible is unknown. Three-digit coordinates exist for the original eight models and
the integer octagon has height 1,560; a uniform height bound and a canonical choice are open. In
higher dimensions the polygon and $P(3,6)$ examples contrast with the nonexistence for the three
spatial eight-point models, and among the eight-point lattice classes 217 of 292 are excluded, four
realized and 71 undecided; a general criterion is open. All-affine asks only that every prescribed
product facet be affine, not every facet that is combinatorially a product (Section~\ref{sec:structure}).
The strict polar-square realizations do not make the prescribed product facets affine.

\paragraph{Tracks.}
The track constructions raise the question of a natural weight convention and of a geometric object
retaining the decorated limiting catchments. The known nonlinear coordinates are computed from the
depths, no affine image of the depths realizes the lattice, and the heptagon's limiting classes are
not all faces of the cosmohedron. Questions about the hyperbolic models and about the catchment
compactification $K_n$ are collected in the companion papers \cite{ccb,ckn}.

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems.
The proofs, text, software, atlases, and other artifacts of this program were primarily
generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code) operating
adversarially: results were reviewed in multi-model audits, each system checking work produced by the other, with machine-checked
Lean~4/Mathlib components where noted. The author designed and directed the research
program --- the choice of problems, the harness and adversarial-audit architecture, and
the cross-domain references that shaped it. \par The finite computations reported here were
checked exactly, many of them by a second, independent program, and the certificates printed in the
appendices accompany the paper with their checkers. Every result that rests on a written argument,
rather than on an exact finite computation alone, is a \emph{proof candidate}: it has not yet been
reviewed outside the program, even where parts of it are also checked in Lean. External review is
pending. \par The decision to circulate this document, and the judgment that the process behind it
makes the results worth a referee's time, are the author's; the mathematics itself awaits external
verification, which is exactly what this document requests. Accordingly, the headline results are
offered as \emph{proof candidates pending external review}, and no claim in this document should be
treated as established until that review has occurred. This external-review preprint is prepared for
public circulation; it is not yet an arXiv version.

\appendix
\section{Printed certificates}\label{app:certificates}
This appendix prints the finite premises behind two negative results: the non-polytopality of the
$C(9,4)$ history lattice (Section~\ref{sec:localglobal}) and the exclusion of convex all-affine
realizations of the three eight-point spatial inputs (Proof candidate~\ref{prop:noaffine}). It can be
checked by hand, against the labelled lattices, and in exact rational arithmetic by a short program
that reads only the lattice and the certificate. The certificate files and the program (standard
library only) accompany the paper in its \texttt{certificates} folder: \texttt{c94\_trace.json},
\texttt{moment\_worked.json.gz}, \texttt{sphere\_worked.json.gz}, \texttt{interior\_worked.json.gz} and
\texttt{verify\_certificates.py}. Incidences, ranks and rational identities are checked exactly; the
geometric implications that join them are the written arguments of the main text. Nothing here is a
new result.

\subsection{The \texorpdfstring{$C(9,4)$}{C(9,4)} propagation trace}\label{app:c94}

\paragraph{Labels.}
The points are $p_i=(i,i^2,i^3,i^4)$, $i=0,\dots,8$. A \emph{cell} is a subset of $\{0,\dots,8\}$,
written as the integer $\sum_{i\in c}2^i$; thus $511$ is the whole configuration. A \emph{family} is a
set of cells, as in the definition of a regular history (Section~\ref{sec:definitions}). Vertices of
the lattice are its 3,798 maximal families, facets are its 1,900 families that cover the root family $\{511\}$ in inclusion order,
and a vertex $v$ lies on a facet $f$ exactly when $\operatorname{family}(f)\subseteq\operatorname{family}(v)$.
Labels are zero-based positions in the list of all vertex families, respectively all facet families,
sorted by the number of cells and then by the integer $\sum_{c}2^{c}$ over the cells $c$ of the family.
For example, facet $9$ is the family $\{63,103,313,365,455,460,504,511\}$, and vertex $88$ is a
family of $19$ cells that contains $63$, $103$ and $511$ but not $313$, $365$, $455$, $460$ or $504$;
hence $88$ is not on facet $9$. The file \texttt{c94\_trace.json} lists the families of the 49
vertices and 58 facets used below; incidence is read from it and from nothing else.

\paragraph{The rule.}
Suppose the lattice is the face lattice of a convex $4$-polytope. Distinct facets have distinct
supporting hyperplanes $H_f$, and two that share a vertex meet in an affine $2$-plane. Three
distinct vertices of a convex polytope are never collinear, so three distinct vertices on two
facets $f,g$ span $H_f\cap H_g$. A vertex off a facet lies strictly off its hyperplane. The
seed and the propagation rule are then as follows.
\begin{itemize}
\item \emph{Seed.} The fourteen vertices on both facets $31$ and $181$ span $H_{31}\cap H_{181}$.
 Vertex $548$ is on neither facet, so it lies off that $2$-plane. The fifteen
 vertices span a hyperplane $\Pi$.
\item \emph{Step.} If three vertices already in $\Pi$ lie on two distinct facets $f,g$, then
 $H_f\cap H_g\subset\Pi$, and every vertex on both $f$ and $g$ lies in $\Pi$.
\item \emph{End.} If $v_1,v_2,v_3\in\Pi$ lie on $f,g$, a vertex $v_4\in\Pi$ lies on $f$ and
 not on $g$, then $v_1,\dots,v_4$ span $H_f$, so $\Pi=H_f$; then no vertex off $f$ may lie in $\Pi$.
\end{itemize}
Table~\ref{tab:c94steps} lists the $27$ steps: each names two facets, three anchor vertices already
in $\Pi$, and the vertices it forces into $\Pi$. They are $34$ new vertices; with the fifteen seed
vertices, $49$ lie in $\Pi$. Table~\ref{tab:c94inc} gives, for each of the $58$ facets named, the
trace vertices on it; every step can be read from the two tables. At the end, vertices $3784$,
$3786$ and $3791$ lie on facets $9$ and $708$ and in $\Pi$; vertex $3789$ lies on facet $9$, not on
$708$, and in $\Pi$; hence $\Pi=H_9$. Vertex $88$ is forced into $\Pi$ at step 27, but is not on
facet $9$. This is the contradiction.

\begin{longtable}{@{}r l l p{0.42\textwidth}@{}}
\caption{The $C(9,4)$ trace. Step, the two facets, the three anchor vertices (already in $\Pi$, on both
facets), and the vertices forced into $\Pi$ (on both facets, not yet in $\Pi$).}\label{tab:c94steps}\\
\toprule
\# & facets & anchors & forced into $\Pi$\\
\midrule
\endfirsthead
\toprule
\# & facets & anchors & forced into $\Pi$\\
\midrule
\endhead
1 & 956, 1659 & 548, 1270, 1272 & 586, 592\\
2 & 345, 961 & 592, 1268, 1270 & 590\\
3 & 354, 992 & 548, 1272, 1274 & 552\\
4 & 952, 1654 & 590, 1268, 1288 & 3032, 3040\\
5 & 975, 1671 & 552, 1274, 1276 & 1104, 1178\\
6 & 449, 1127 & 1178, 1276, 1278 & 1186\\
7 & 481, 1186 & 1288, 1290, 3040 & 3048\\
8 & 56, 220 & 3032, 3040, 3048 & 3014, 3024, 3104, 3112\\
9 & 27, 174 & 1104, 1178, 1186 & 1162, 1170\\
10 & 1091, 1715 & 1162, 1186, 1278 & 1230\\
11 & 1143, 1736 & 1284, 1290, 3048 & 2900\\
12 & 359, 998 & 590, 3024, 3032 & 560\\
13 & 445, 1122 & 1162, 1170, 1230 & 1234\\
14 & 477, 1180 & 1284, 1286, 2900 & 2904\\
15 & 486, 1193 & 1230, 1292, 1294 & 1260\\
16 & 698, 1519 & 2900, 3104, 3112 & 2978\\
17 & 1150, 1744 & 1280, 1286, 2904 & 3784\\
18 & 1152, 1747 & 1260, 1282, 1294 & 3786\\
19 & 772, 1571 & 560, 3014, 3024 & 96\\
20 & 80, 368 & 560, 590, 592 & 562\\
21 & 101, 500 & 1230, 1234, 1260 & 1264\\
22 & 137, 732 & 2900, 2904, 2978 & 2982\\
23 & 241, 789 & 96, 560, 562 & 98\\
24 & 363, 1003 & 562, 586, 592 & 556\\
25 & 474, 1177 & 1260, 1264, 3786 & 3789\\
26 & 705, 1527 & 2904, 2982, 3784 & 3791\\
27 & 777, 1577 & 98, 556, 562 & 88\\
\bottomrule
\end{longtable}

\begin{longtable}{@{}r p{0.80\textwidth}@{}}
\caption{For each of the $58$ facets of the trace, the trace vertices (of the $49$) lying on it. The seed
consists of the facets $31,181$ and the vertices $1268,1270,\dots,1294$ and $548$.}\label{tab:c94inc}\\
\toprule
facet & trace vertices on it\\
\midrule
\endfirsthead
\toprule
facet & trace vertices on it\\
\midrule
\endhead
9 & 3784, 3786, 3789, 3791\\
27 & 1104, 1162, 1170, 1178, 1186\\
31 & 1268, 1270, 1272, 1274, 1276, 1278, 1280, 1282, 1284, 1286, 1288, 1290, 1292, 1294\\
56 & 3014, 3024, 3032, 3040, 3048, 3104, 3112\\
80 & 560, 562, 590, 592\\
101 & 1230, 1234, 1260, 1264\\
137 & 2900, 2904, 2978, 2982\\
174 & 1104, 1162, 1170, 1178, 1186\\
181 & 1268, 1270, 1272, 1274, 1276, 1278, 1280, 1282, 1284, 1286, 1288, 1290, 1292, 1294\\
220 & 3014, 3024, 3032, 3040, 3048, 3104, 3112\\
241 & 96, 98, 560, 562\\
345 & 590, 592, 1268, 1270\\
354 & 548, 552, 1272, 1274\\
359 & 560, 590, 3024, 3032\\
363 & 556, 562, 586, 592\\
368 & 560, 562, 590, 592\\
445 & 1162, 1170, 1230, 1234\\
449 & 1178, 1186, 1276, 1278\\
474 & 1260, 1264, 3786, 3789\\
477 & 1284, 1286, 2900, 2904\\
481 & 1288, 1290, 3040, 3048\\
486 & 1230, 1260, 1292, 1294\\
500 & 1230, 1234, 1260, 1264\\
698 & 2900, 2978, 3104, 3112\\
705 & 2904, 2982, 3784, 3791\\
708 & 3784, 3786, 3791\\
732 & 2900, 2904, 2978, 2982\\
772 & 96, 560, 3014, 3024\\
777 & 88, 98, 556, 562\\
789 & 96, 98, 560, 562\\
952 & 590, 1268, 1288, 3032, 3040\\
956 & 548, 586, 592, 1270, 1272\\
961 & 590, 592, 1268, 1270\\
975 & 552, 1104, 1178, 1274, 1276\\
992 & 548, 552, 1272, 1274\\
998 & 560, 590, 3024, 3032\\
1003 & 556, 562, 586, 592\\
1091 & 1162, 1186, 1230, 1278, 1292\\
1122 & 1162, 1170, 1230, 1234\\
1127 & 1178, 1186, 1276, 1278\\
1143 & 1284, 1290, 2900, 3048, 3104\\
1150 & 1280, 1286, 2904, 3784\\
1152 & 1260, 1282, 1294, 3786\\
1177 & 1260, 1264, 3786, 3789\\
1180 & 1284, 1286, 2900, 2904\\
1186 & 1288, 1290, 3040, 3048\\
1193 & 1230, 1260, 1292, 1294\\
1519 & 2900, 2978, 3104, 3112\\
1527 & 2904, 2982, 3784, 3791\\
1571 & 96, 560, 3014, 3024\\
1577 & 88, 98, 556, 562\\
1654 & 590, 1268, 1288, 3032, 3040\\
1659 & 548, 586, 592, 1270, 1272\\
1671 & 552, 1104, 1178, 1274, 1276\\
1715 & 1162, 1186, 1230, 1278, 1292\\
1736 & 1284, 1290, 2900, 3048, 3104\\
1744 & 1280, 1286, 2904, 3784\\
1747 & 1260, 1282, 1294, 3786\\
\bottomrule
\end{longtable}

\paragraph{What the program checks.}
It derives every incidence from the families, requires the seed facets to be distinct and to contain
the fourteen seed vertices, requires $548$ not to lie on both, and then for each step that
the facets are distinct, the three anchors are distinct and already forced, every forced vertex is new,
and all anchors and forced vertices lie on both facets; it finishes with the five end conditions.
All $265$ incidences the trace uses are individually required. Against the full lattice (3,798
vertices, 1,900 facets) the families and the derived incidences of the 58 by 49 pairs agree with the
labelled data.

\subsection{A worked exclusion: the moment input}\label{app:moment}
This subsection follows the argument of Proof candidate~\ref{prop:noaffine} for the moment input $n=8$
through every finite premise it uses, in one binding group. The sphere and interior inputs run
through the same steps; their data are summarized at the end. The argument is stated for a supposed
convex realization in $\R^4$ with the target face lattice in which every required product facet is
an affine product, with all facet normals free.

\paragraph{Setting and notation.}
The lattice is that of moment $n=8$ (Table~\ref{tab:models}), with $1{,}680$ vertices and $704$
facets. Its cells are subsets of
$\{0,\dots,7\}$. Facets are classified by their \emph{big} cells, those with at least five points:
\emph{vertex facets} have none; \emph{edge facets} one five-point cell; \emph{hexagon facets} $Q$
one six-point cell; \emph{squares} two five-point cells; \emph{base facets} $T$ one five-point cell
and one six-point cell (hexagonal prisms); \emph{base cubes} three five-point cells; and the eight
\emph{big facets} $F_i$ have the single
seven-point cell $\{0,\dots,7\}\setminus\{i\}$, with outward normal $\ell_i$. Write $n_f$ for the
outward normal of a facet $f$, $z_v$ for that of a vertex facet $v$, and $x_u\in\R^4$ for the position
of the lattice vertex $u$.

A required product facet is a prism: its two caps $g,h$ are ridges, and each vertex of the cap $g$ is
joined by an edge (a \emph{rung}) to exactly one vertex of the cap $h$. Affine product means that all
rungs are translates. For rungs $a_0b_0$ and $ab$ ($a_0,a\in g$, $b_0,b\in h$) this is the
\emph{product row}
\[
 \rho_f(a_0,b_0;a,b)\;=\;x_b-x_a-x_{b_0}+x_{a_0}\;=\;0 .
\]
For a square the same holds along each of its three axes. The prescribed moment products are
$558$ facets ($302$ edge facets, $52$ hexagon facets, $24$ base facets, $162$ squares and $18$ base
cubes), giving $3{,}570$ rows of rank $1{,}314$ in the $1{,}680$ positions; the program
recomputes these numbers from the lattice. Every identity below is an exact rational
combination of product rows (and, where stated, of the following two kinds of row), checked in
Fractions: a \emph{zero-slack row} $e_v$ for a vertex $v$ of $F_i$, which expresses that $\ell_i\cdot x_v$
equals the support constant of $F_i$ (so a difference of such rows, with coefficients summing to zero,
is annihilated by $\ell_i$); and the \emph{conditional rows} of Step~6.

\paragraph{The binding group.}
The group is $T\in\{615,629,698\}$: three base facets with the same five-point cell $Z=\{0,1,2,3,4\}$ and
six-point cells whose complements are the pairs $\{2,3\}$, $\{0,3\}$, $\{0,1\}$. The base facets $615$ and
$629$ share the square $610$, whose two vertical edge facets are $84$ and $350$; $629$ and $698$ share the
square $622$, with vertical edge facets $168$ and $380$. Each $T$ has two hexagon facets as caps, eighteen
base-edge facets (six vertical, with cell $Z$) and six vertical squares forming a six-cycle. The program
recomputes all of this from the incidences. Subscripts of $N$ denote complementary pairs.

\paragraph{Step 1: independent normals (48 translated-edge identities).}
\emph{As in the argument for Proof candidate~\ref{prop:noaffine}.} If facets $A,B$ had parallel, hence antiparallel, normals, the
affine slack $u$ at $A$ would vanish on $A$, equal some $\beta>0$ on $B$, and lie strictly between $0$ and
$\beta$ at vertices off both. If target vertices $a\in A$, $b\in B$, $c\notin A$, $d\notin B$ satisfy
$x_d-x_c=x_b-x_a$, then $u(c)+(\beta-u(d))=0$, a sum of two positive numbers. So such $A,B$ have independent
normals. The group needs $48$ pairs: the end-vertex facets of each of the $46$ distinct base edges of the three $T$
(eighteen per $T$, shared edges counted once), and the opposite vertical edge facets of the two shared squares
($84,350$ and $168,380$). Each is an exact identity $x_d-x_c-x_b+x_a=\sum_k c_k\rho_k$ between two actual
edges; the file holds $48$ of them, with $576$ product-row terms in all. The shortest take one row. For the
pair of vertex facets $A=83$, $B=88$, with $a=161$, $b=163$, $c=20$, $d=22$:
\[
x_{22}-x_{20}-x_{163}+x_{161}\;=\;-\rho_{31}(20,22;120,122) - \rho_{93}(160,162;161,163) - \rho_{130}(120,160;122,162)
\]
(the right-hand side telescopes through the vertices $120,122,160,162$).

\paragraph{Step 2: one direction plane for each six-point class.}
For a hexagon facet $Q$ with six-point cell $C$ the cap polygon $Q\cap g$ is a $12$-gon whose six alternating
rungs lie in the six edge facets of $Q$, one for each five-point subset of $C$. Three edges of a convex
polygon are never all parallel, so these rungs span a plane $D_C$. \emph{Zone identities} state that two
edge facets with the same five-point cell have rungs equal up to sign, so $D_C$ is the same plane for every
hexagon facet of class $C$ (the six reference rungs are common). The file holds $52$ zone records
($16$ classes, $36$ non-reference identities, $467$ terms); an example, for the edge facets $20$ and $18$ of
the cell $\{0,1,4,5,7\}$, with rungs $x_{17}-x_{13}$ and $x_{18}-x_{14}$, is
\[
(x_{17}-x_{13})-(x_{18}-x_{14})\;=\;-\rho_{20}(13,17;15,19) + \rho_{22}(14,18;15,19)
\]
The program verifies that the twelve caps of the six hexagon facets of the group are $12$-cycles of
actual edges with six distinct rungs, each a rung of its edge facet, and that the hexagon of each seed
cap of Step~3 has the same six reference classes as the group's hexagons. Put $N_C=D_C^\perp$.

\paragraph{Step 3: cap seeds.}
For each complementary pair $\{a,b\}$ the file holds one cap certificate: three distinct edges of one
$12$-gon cap of that class, each with two exact identities showing that it is annihilated by $\ell_a$ and
by $\ell_b$. The three edges span $D_C$, hence $\operatorname{span}(\ell_a,\ell_b)\subseteq N_C$, also
when the two normals happen to be parallel. For the edge $(1056,1064)$ of the cap of facets $626,630$
(class $\{1,3\}$), the two identities are
\[
\begin{gathered}x_{1064}-x_{1056}\;=\;-\rho_{626}(1056,1512;1064,1520) - e_{1512} + e_{1520} \qquad(\text{annihilated by }\ell_{1})\\ x_{1064}-x_{1056}\;=\;-e_{1056} + e_{1064} \qquad(\text{annihilated by }\ell_{3})\end{gathered}
\]
Five caps are included (pairs $23,03,01$ for the group, $13$ and $02$ for Step~6; $253$ terms in all).

\paragraph{Step 4: one apex line for each base facet $T$.}
Let $Q$ be a hexagon cap of $T$ with class $C$. The normals $n_Q,n_T$ are independent (distinct facets that
meet) and annihilate $D_C$, so $N_C=\operatorname{span}(n_Q,n_T)$. For a vertical edge facet $E$ with end
vertex facets $v,w$, the affine prism of $E$ and the independent end normals of Step~1 give
$n_E\in L_E=\operatorname{span}(z_v,z_w)$. If $v$ lies on $Q$, the vertex facet $v$ is a lateral facet of
the prism $Q$ (checked), so $z_v$ annihilates the rung of $Q$. The only line of $N_C$ with this property is
$\operatorname{span}(n_Q)$, because $n_T$ pairs nontrivially with that rung, and $z_v\not\parallel n_Q$; hence
$z_v\notin N_C$. The edge lying on $v,E,Q,T$ is not a flag edge (the program finds it: $36$ such edges in
the group), so the four normals have rank at most three, and $L_E\cap N_C$ is exactly one line $X_E$. Two
adjacent vertical edge facets lie in a vertical square $S$, a parallelepiped (checked: eight vertices, six
ridges, opposite lateral pairs disjoint) whose axes make $W_S=\operatorname{span}(n_S,n_E,n_H)$
three-dimensional and exclude $n_T$; the $72$ corner edges of these squares (checked) place the end normals
in $W_S$. Then $N_C\cap W_S$ is one line containing both $X_E$, so adjacent vertical edges have the same
line, and the six-cycle gives a single nonzero line $X_T$.

\paragraph{Step 5: the three base facets share a line.}
Two base facets $T,T'$ sharing a square $S$ with opposite vertical edge facets $E,E'$ have $L_E\ne L_{E'}$.
Otherwise a plane $U$ would contain the independent $n_E,n_{E'}$, hence $n_S$ (prism relation of the cube),
and, for a horizontal edge facet $H$ of the square, $n_H$, contradicting that $n_S,n_E,n_H$ are independent.
This uses Step~1 for both the end-vertex pairs and the opposite pair. Two distinct planes meet in at most
a line, and both contain $X_T$ and $X_{T'}$, so these coincide. The group is linked through $610$ and $622$
(checked), so there is one nonzero line $X\subset N_{23}\cap N_{03}\cap N_{01}$.

\paragraph{Step 6: closing the moment case.}
\emph{Parallel pairs.} The file holds three line certificates for the pairs $03$, $13$, $02$: the
normals $\ell_a,\ell_b$ of $F_a,F_b$ cannot be parallel, since a third facet
(facet $157$ for $03$ and for $13$, facet $151$ for $02$, each a base cube with eight vertices) would then lie
in a hyperplane perpendicular to them, so that three distinct facets would have parallel normals, and
at most two facets have normals on a line. For every vertex $v$ of the third facet other than a chosen
origin $o$ the file gives an exact identity $x_v-x_o=\dots$ in product rows, zero-slack rows of $F_a$ and,
under the parallel hypothesis, rows $x_{v'}-x_{v''}$ for two vertices of $F_b$ (which $\ell_a$ then annihilates),
so that $\ell_a\cdot(x_v-x_o)=0$ for all vertices of the third facet ($7$ per pair; $230$ terms in all).
In particular $N_{03}=\operatorname{span}(\ell_0,\ell_3)$ is a plane.

\emph{Polygon-shadow stars.} Suppose several facet normals lie in a $2$-plane $W$. Projecting along
$W^\perp$ sends those facets to edges of a convex polygon, and intersecting facets to intersecting edges. An
edge meets only two others, so no facet that meets three others can have all four normals in $W$.
\emph{Suppose $N_{01}=N_{03}=:W$.} Then $\ell_1\in W$, so $N_{13}=\operatorname{span}(\ell_1,\ell_3)=W$ and the
cap directions of all three classes $01,03,13$ lie in $W^\perp$. The facet $702=F_1$ has normal $\ell_1\in W$.
Each of the facets $206$, $562$, $626$ contains two incident edges whose directions are exact rational
combinations of product rows and of \emph{conditional rows} $x_b-x_a$ for two vertices $a,b$ of a cap
polygon of the three classes (such a difference lies in $W^\perp$ by the hypothesis); two independent
directions in $W^\perp$ force $n_f\in W$. The facet $702$ meets each of $206,562,626$, so the star
contradicts the shadow lemma. Hence $N_{01}\ne N_{03}$ and $N_{01}\cap N_{03}=\operatorname{span}(\ell_0)$.
The same argument with the star $630=F_3,130,398,613$ for the triple $023$ gives
$N_{23}\cap N_{03}=\operatorname{span}(\ell_3)$. The line $X$ would equal both $\operatorname{span}(\ell_0)$
and $\operatorname{span}(\ell_3)$, which are distinct. This is the contradiction.

The linear algebra of this last step also has a five-row exact certificate. Write $r$ for rank and take
vectors $a=\ell_0$, $b=\ell_3$, $c,d$ spanning the other two planes with $x\ne0$ the common line: then
$r(abx)=r(acx)=r(bdx)=2$, $r(abc)=r(abd)=3$, $r(x)=1$. The sum of the five nonnegative expressions
\begin{align*}
&r(abx)+r(acx)-r(abcx)-r(ax),\quad r(abcx)-r(abc),\quad r(abx)+r(bdx)-r(abdx)-r(bx),\\
&r(abdx)-r(abd),\quad r(ax)+r(bx)-r(abx)-r(x)
\end{align*}
equals $r(abx)+r(acx)+r(bdx)-r(abc)-r(abd)-r(x)=-1$ after substitution (monotonicity and
submodularity of rank are recalled). The program adds the five rows and checks the cancellation.

\paragraph{Sphere and interior.}
The sphere and interior inputs ($1{,}648$ and $2{,}080$ vertices, $672$ and $996$ facets)
use only the products of the paper's list for them (no base cubes). Their binding groups and triples, and the
data of the three files, are:
\begin{center}\small
\begin{tabular}{@{}l c c c@{}}
\toprule
 & moment & sphere & interior\\
\midrule
binding group $T$ & $615,629,698$ & $80,128,344$ & $305,939,988$\\
class pairs of the group & $23,03,01$ & $56,36,45$ & $36,03,02$\\
triples with the shadow stars & $013$, $023$ & $356$, $456$ & $023$, $036$\\
star cases & $2$ & $8$ & $8$\\
line certificates (pairs) & $03,13,02$ & $45$ & none\\
translated-edge identities & $48$ & $48$ & $48$\\
zone records & $52$ & $35$ & $55$\\
cap certificates & $5$ & $5$ & $5$\\
product rows used & $314$ & $248$ & $412$\\
exact identities checked & $147$ & $162$ & $165$\\
\bottomrule
\end{tabular}
\end{center}
For the sphere the common line lies in $N_{56}\cap N_{36}=\operatorname{span}(\ell_6)$, which misses
$N_{45}$ because the triple $456$ has rank three; for the interior it lies in
$N_{36}\cap N_{03}=\operatorname{span}(\ell_3)$, which misses $N_{02}$ because the triple $023$ has rank three.
Rank at most two for a triple means that no pair is parallel and the three normals share a plane, or
that one named pair is parallel. For sphere and interior each such case of each of the two triples is
closed by a star, except $\{4,5,6\}$ with $4\parallel5$ for the sphere, which is closed by the line
certificate for the pair $45$.

\paragraph{What is and is not covered.}
The three files check the finite premises of one binding group each, and the program rebuilds every
structural fact it uses from the lattice. It does not check the convex-geometric implications, which are
the written argument of Proof candidate~\ref{prop:noaffine}. The \texttt{k22} subfolder supplies exact
finite-premise certificates for all 217 class exclusions of Section~\ref{sec:realizations}, checked by
\texttt{python3 verify\_certificates.py k22 k22} from the \texttt{certificates} folder; again the
geometric implications are the written ones. The \texttt{affine4d} subfolder holds the four
all-affine realizations in $\R^4$ of Section~\ref{sec:realizations} (the eight points, the labelled
lattice and the facet planes of each), checked by \texttt{python3 verify\_affine4d.py}, which rebuilds the
prescribed products from the lattice and solves every vertex exactly.

\section{A real realization of the last corank-four lattice}\label{app:real}
Of the 29 corank-four configurations of Section~\ref{sec:census} in which W fails, 28 have exact
rational 4-polytope realizations. No rational point is known for the last. This appendix gives a real
one by an existence argument: a rational centre and radius, three written arguments, and a checker that
decides their finite hypotheses in integer arithmetic. The coordinates of the realization are known only
to within the ball, and the conclusion rests on the three arguments below.

\paragraph{The lattice and the system.}
The configuration is the seven points $(0,0)$, $(1,0)$, $(2,0)$, $(-3,4)$, $(9,6)$, $(2,-6)$, $(8,-4)$ in
the plane, three of them on a line through the interior of the hull. Its regular-history lattice has
$f$-vector $(740,1652,1166,254)$ and 3,520 vertex--facet incidences. The unknowns are points
$x_v\in\R^4$ and normals $n_f\in\R^4$, 3,976 coordinates in all. A realization needs $n_f\cdot x_v=1$
on every incidence and slack $1-n_f\cdot x_v>0$ off them. These equations are dependent: the certificate
fixes 478 coordinates at rational values and keeps 3,498 of the 3,520 rows, so that the kept system is
square in the remaining free coordinates. It drops 22 rows, and gives a dyadic centre $z_0$ for the free
coordinates and the radius $r=2^{-231}$. Below, $B$ is the closed ball of radius $r$ about $z_0$ in the
sup norm, with the fixed coordinates held exact.

\paragraph{First argument: one zero of the kept rows.}
Let $F$ be the map on the free coordinates given by the kept rows $n_f\cdot x_v-1$, let $J_0$ be its
Jacobian at $z_0$, and let $A$ be a square rational matrix. Each row has at most eight nonzero first
partials, and each moves by at most $r$ on $B$, so $\|J(z)-J_0\|_\infty\le 8r$; expanding the four
products gives a remainder at most $4r^2$. Take $a\ge\|A\|_\infty$, $q\ge\|I-AJ_0\|_\infty$ and
$\eta\ge\|F(z_0)\|_\infty$. On $B$, the map $G(z)=z-AF(z)$ has Lipschitz constant at most $q+8ar$, and
$\|G(z)-z_0\|_\infty\le a\eta+qr+4ar^2$. If the first is below $1$ and the second is at most $r$, Banach's
theorem gives exactly one fixed point of $G$ in $B$. Since $q<1$, the matrix $AJ_0$ is invertible, hence so
is $A$, and the fixed point is a zero of $F$. This is uniqueness in $B$ with these fixed coordinates, and
nowhere else.

\paragraph{Second argument: the dropped rows.}
An \emph{open prism} consists of $k\ge3$ base vertices $b_i$ and $k$ top vertices $t_i$, all distinct, with
indices taken modulo $k$; a pair of facets $C_1,C_2$ containing every $b_i$; and for each $i$ a pair of
side facets $L_i,M_i$ containing $b_i,b_{i+1},t_i,t_{i+1}$. Its $10k$ incidences must be distinct rows,
and it must lie inside no facet. Let the dropped row be $(M,v)$ on one side, and rotate the indices so
that this side is $i=k-1$, with $M=M_{k-1}$ and $L=L_{k-1}$. Require the following on all of $B$, where
affine independence means independence of the homogeneous vectors $(x,1)$.
\begin{itemize}
\item[(a)] The equations of $C_1,C_2$ are independent, and so are those of each pair $L_i,M_i$.
\item[(b)] $b_0,b_1,b_2$ are affinely independent, and with $t_0$ they span a 3-dimensional affine space $U$.
\item[(c)] $b_i,b_{i+1},t_i$ are affinely independent for $i=0,\dots,k-2$.
\item[(d)] The three vertices of the last side other than $v$ are affinely independent.
\item[(e)] The functional $n_L\cdot x-1$ is nonzero at one of $b_0,b_1,b_2,t_0$, so $L$ does not contain $U$.
\item[(f)] The row $(M,v)$ occurs on the last side only, and is not a base row.
\end{itemize}
Suppose every other row of the prism holds. By (a) and (b), the 2-plane $H_{C_1}\cap H_{C_2}$ is spanned by
$b_0,b_1,b_2$, so every $b_i$ lies in $U$. If $t_i\in U$, then by (a) and (c) the 2-plane
$H_{L_i}\cap H_{M_i}$ is spanned by $b_i,b_{i+1},t_i$, so it lies in $U$; by (f) its rows hold, so
$t_{i+1}$ lies on it. Hence all the tops lie in $U$. By (e), $U\cap H_L$ is a 2-plane, and by (d) it is spanned by
the last side's three vertices other than $v$. Those three lie on $H_M$, so $U\cap H_L\subset H_M$. Since $v$
lies in $U\cap H_L$, it lies on $H_M$. The certificate lists its 22 dropped rows in an order in which every
other row of each prism is kept or already derived, so by induction all 3,520 incidences hold at the
zero of the first argument.

\paragraph{Third argument: the face lattice.}
Let $\mathcal L$ be the intersection closure of the facet vertex sets, with the full vertex set included.
Suppose every singleton is in $\mathcal L$, that $\mathcal L$ is graded with atoms of rank one and top of
rank five, and that every length-two interval above a nonempty element is a diamond. Suppose also that
every incidence is exact and every other slack is strictly positive, for points in $\R^4$. Then the face
lattice of $P=\operatorname{conv}\{x_v\}$ is $\mathcal L$, with an empty face adjoined.

Each $H_f$ supports $P$. For $G\in\mathcal L$, intersecting the supporting faces of the facets containing
$G$ gives a face $\Phi(G)$, and closure shows that it is the convex hull of the points labelled by $G$. In
particular $\Phi(\{v\})$ is a point, so the labelled points are distinct extreme vertices of $P$. If
$G\not\subset H$, some facet containing $H$ omits a vertex of $G$, and strictness puts that vertex off
$\Phi(H)$; so $\Phi$ is a strict order embedding. A maximal chain gives five strictly increasing nonempty
faces in $\R^4$, so their dimensions are $0,\dots,4$ and $\dim\Phi(G)=\operatorname{rank}(G)-1$.

Surjectivity goes by induction on rank. At rank two, $\Phi(G)$ is a segment whose endpoints are labelled
extreme points, hence images of atoms. At higher rank, let $H$ be covered by $G$. Then $\Phi(H)$ is a facet
of $\Phi(G)$, whose ridges are by induction the images of elements $K$ covered by $H$. The diamond $[K,G]$
supplies exactly one other $H'$ covered by $G$ and covering $K$. A ridge lies in exactly two facets, and the
facet graph of a polytope is connected, so every facet of $\Phi(G)$ is an image. Every proper face lies in a
facet, so the induction reaches it too.

\paragraph{The certificate.}
The folder \texttt{certificates/real011} holds the lattice (\texttt{lattice.json.gz}), the centre, fixed
coordinates and ordered prisms (\texttt{certificate.json.gz}), and the checker. It runs as
\texttt{python3 check\_certificate.py certificate.json.gz lattice.json.gz}, reads only those two files,
stops at the first refusal and takes about a minute. It needs NumPy and SciPy, which only nominate
candidates, and python-flint for one integer matrix product. In turn, it checks the lattice hypotheses of the third argument; the inequalities of the first; strict
slack on every non-incidence and the separation of every vertex pair, over all of $B$; rank witnesses on the
facets and vertices, as a cross-check; and the hypotheses of the second, for each of the 22 rows in its
order. Floating point only nominates $A$ and the minors. Every verdict is decided in integer and rational
arithmetic, with outward rounding that can cause a refusal but not an acceptance. So, if the three arguments hold, an
acceptance means that at the zero of the first argument all incidences are exact, every other slack is
positive, and the lattice is the face lattice of the convex hull of the $x_v$.

On this certificate it accepts, with $\|A\|_\infty$ about $1.7\times10^5$, $q$ below $10^{-9}$, and
$\|G(z)-z_0\|_\infty$ at most $0.056\,r$. Every non-incident slack exceeds $9.99\times10^{-4}$ on $B$,
and any two vertices differ by more than $4.4\times10^{-4}$ in some coordinate.

\paragraph{Calibration.}
The same construction was run on five other configurations of the census with known exact rational realizations.
Each certificate is accepted, its fixed coordinates equal the exact point's, the exact point lies inside
its ball, and that point moved by $2^{-200}$ in one free coordinate lies outside. Complete facet enumeration
of the exact points agrees with the lattice in all five. These certificates are several megabytes each and are not
in the folder. For the present lattice, eight further starting points also give accepted certificates. Their
balls are pairwise disjoint, so the points differ, though this does not show that they are projectively inequivalent.

\paragraph{What this does not say.}
No rational coordinates are known, and this does not decide whether any exist. The free coordinates are
algebraic, being a nonsingular zero of a rational system, and are known here only to within the ball. The
arguments are written mathematics and are not machine-checked. The arithmetic relies on Python's integers
and fractions and on python-flint's integer matrices.

\section{Every-polygon affine products}\label{every-polygon-affine-products-a-proof-candidate}

This appendix gives the argument for the every-polygon construction of
Section~\ref{sec:realizations} in six lemmas, each a proof candidate, using the recalled background
specified below. All six lemmas are also checked in Lean for every
strictly increasing parameter sequence, with the recalled facts about polygon triangulations and the
associahedron proved there (Section~\ref{sec:computations}).

\subsection*{Outline of the argument}
The construction and its statement are in Section~\ref{sec:realizations}. The following outline
summarizes the six lemmas below.
\begin{proof}[Proof candidate outline]
For increasing parameters $t_i$, on zero-sum vectors the metric satisfies
\[
 u^tKu=2\sum_j(t_{j+1}-t_j)\left(\sum_{i\leq j}u_i\right)^2,
 \qquad K_{ij}=-\lvert t_i-t_j\rvert.
\]
The tangent spaces of dissection cells are orthogonal: fixing a parameter in one cell makes
the distance kernel affine on the separated cell, whose tangent vectors have zero zeroth
and first moments. Explicit circumcentre formulas give cosphericity and strict centre
interiority for every subpolygon, including unequal parameter gaps; for equal spacing,
cosphericity is the classical result recalled below.

For a maximal binary hierarchy, assign to each split $C=A\cup B$ the vector
$q_C=c_A+c_B-c_C$, with cell circumcentres embedded in the full coordinate space.
The nonzero $q_C$ form an orthogonal basis. The vertex, using the metric pairing, is
\[
 X_{\mathcal T}=\sum_{C\text{ split in }\mathcal T}
 \frac{T^{\#C}-T^{\#A}-T^{\#B}}{\lVert q_C\rVert_K^2}\,q_C.
\]
The dissection rays are sums over ancestor-closed sets of splits. Their flag cones form a
complete simplicial fan. Merging orders of independent splits gives convex hierarchy cones,
with coefficients satisfying $\alpha_{\rm ancestor}\geq\alpha_{\rm descendant}\geq0$;
the supports telescope to $T^n-\sum_{C\in F}T^{\#C}$.
The split coefficients are positive for $T>2$. Writing $k=\#C$, the children
satisfy $\#A+\#B=k+2$ with $3\leq\#A,\#B\leq k-1$, so convexity in the exponent gives
$T^{\#A}+T^{\#B}\leq T^{k-1}+T^3$. For $k=4$ the coefficient is $T^3(T-2)>0$; for
$k\geq5$, $T^k-T^{k-1}-T^3>T^{k-1}-T^3>0$. Fewer vertices in each child alone
would not suffice.

Commuting splits give linear walls. For two consecutive splits in one cell, the local
three-cell direction is $r=aq+bq'$ with $a,b>0$ and $a+b>1$. The wall polynomial has
positive leading term $(a+b-1)T^{\#C}$. A quadrilateral flip gives $2T^4-4T^3$.
There are finitely many walls for fixed input. Write a wall polynomial as
$p(T)=a_dT^d+\sum_{j<d}a_jT^j$ with $a_d>0$. If $T\geq1$ and
$T>\sum_{j<d}\lvert a_j\rvert/a_d$, then $\sum_{j<d}\lvert a_j\rvert T^j\leq T^{d-1}\sum_{j<d}\lvert a_j\rvert<a_dT^d$,
so $p(T)>0$. The largest single ratio $\lvert a_j\rvert/a_d$ would not suffice: $T^2-3T-3$ is
negative at $T=3.1$. Taking $T>2$ above this sum bound for each of the finitely many walls
makes every noncommuting wall strict. The nonagon bound $1419/32=(505+914)/32$ below has this
sum form. The resulting continuous support function is globally convex, with exactly
the hierarchy cones as its maximal linearity cones. The dissection rays give the full
labelled vertex--facet incidence and hence the intended face lattice.

On a facet, hierarchy choices within its cells and above its frontier vary independently.
The displayed vertex formula separates their contributions into orthogonal direction spaces.
Every factor tuple occurs and their ranks sum to $n-4$, giving the prescribed affine
Cartesian product on taking convex hulls.
\end{proof}

\subsection{Scope, conventions, and recalled
inputs}\label{scope-conventions-and-recalled-inputs}

Let \(n\ge3\), let \(t_0<\cdots<t_{n-1}\) be rational, and put
\(p_i=(t_i,t_i^2)\). A cell is a subpolygon with its inherited cyclic
order; its parameters, after sorting, still increase. For \(a<b<c\),
write \[
 [abc]=(t_b-t_a)(t_c-t_a)(t_c-t_b).
\] This is \textbf{doubled} triangle area. A triangulation \(\tau\) has
GKZ vector \[
 Y_i(\tau)=\sum_{\{a,b,c\}\in\tau:\ i\in\{a,b,c\}}[abc].
\] The following background is \textbf{recalled}, not derived here: the
polygon GKZ secondary polytope is the simple associahedron; its faces
are the noncrossing dissections; the face of a dissection is the affine
sum of the secondary polytopes of its cells; its tangent space is the
kernel of the three affine-coordinate moments; and polygon
triangulations are connected by flips. The elementary edge criterion for
a linear functional on a polytope and the radial subdivision of a
pointed cone are also used explicitly.

The cosmohedron's prescribed combinatorics and its facet factor labels
are recalled from Ardila-Mantilla--Arkani-Hamed--Figueiredo--Vazão,
\emph{Combinatorics of the Cosmohedron},
\cite[Theorem 1.1 and Proposition 5.3]{combinatorics}. The facets are
proper noncrossing dissections; a vertex is a maximal binary hierarchy;
incidence means that every cell of the dissection occurs in that
hierarchy. The additional facet factor is the \textbf{bracket
associahedron of the dual tree}, equivalently the graph associahedron of
its \textbf{line graph}. It is not the graph associahedron on the cell
vertices.

Equal-spacing cosphericity is recalled through Ceballos--Ziegler,
\cite[Theorem 3.1]{ceballosziegler}, which attributes the parabola case
to Reiner--Ziegler \cite{reinerziegler}. The arbitrary-gap calculation
below is supplied in full; no independence or novelty claim is made for
its equal-spacing specialization.

All embeddings of cell vectors into the full coordinate space extend by
zero. Norms and pairings are always those of \[
 K_{ij}=-|t_i-t_j|,\qquad
 V=\left\{u:\sum_i u_i=\sum_i t_i u_i=\sum_i t_i^2u_i=0\right\}.
\] Although \(K\) is not a positive metric on all of \(\mathbb R^n\), it
is positive definite on the zero-sum subspace and hence on \(V\). The
constructed vertices below lie in \(V\), whereas the centres lie in the
appropriate affine GKZ spaces. Outward supports are paired using \(K\);
an ordinary coordinate covector is \(Kn_F\), or its restriction to a
tangent chart. Scaling a normal by a positive number requires scaling
its support by that same number.

\subsubsection{Dependency order}\label{dependency-order}

The proofs use \(1\to2\to3(a)\to4\to5\to3(b)\to6\). Lemma 3(a)
constructs a complete fine fan and convex unions covering the space. The
\textbf{face-to-face assertion for the merged cones} is concluded in
3(b) from the strict support construction of Lemma 5. Lemmas 4 and 5
require only the fine fan, so there is no assumption that an arbitrary
convex merging of fan cones is again a fan.

\subsection{Lemma 1. Explicit centres, cosphericity, and strict
interiority}\label{lemma-1.-explicit-centres-cosphericity-and-strict-interiority}

\textbf{Statement (proof candidate).} For every cell with parameters
\(s_0<\cdots<s_{m-1}\), let \(D=s_{m-1}-s_0\), \(h_i=s_{i+1}-s_i\), and
\[
 S_j=D^j-\sum_{i=0}^{m-2}h_i^j,\qquad
 \beta=\frac{3S_5}{5S_3}.
\] For \(m\ge3\), \(S_3>0\). Its GKZ circumcentre is the following
rational vector: \[
 c_i=\frac{\beta(h_{i-1}+h_i)-h_{i-1}^3-h_i^3}{2}\quad(1\le i\le m-2).
 \tag{1.1}
\] For a completely explicit endpoint formula, set \[
 a_j=(s_j-s_0)(s_{j+1}-s_0)(s_{j+1}-s_j),\quad
 M_0=3\sum_{j=1}^{m-2}a_j,\quad
 M_1=\sum_{j=1}^{m-2}a_j(s_0+s_j+s_{j+1}),
\] \[
 R_0=M_0-\sum_{i=1}^{m-2}c_i,\quad
 R_1=M_1-\sum_{i=1}^{m-2}s_i c_i,\quad
 c_{m-1}=\frac{R_1-s_0R_0}{D},\quad c_0=R_0-c_{m-1}.
 \tag{1.2}
\] All triangulation vectors are equidistant from \(c\). For every
proper diagonal with contiguous side \(Q\), the inward diagonal-height
slack at \(c\) is \[
 A(Q)\,[\beta(P)-\beta(Q)]>0,\qquad
 A(Q)=\frac{D_Q^3-\sum_{h\text{ in }Q}h^3}{6}.
 \tag{1.3}
\] Thus \(c\) lies in the relative interior of the cell's secondary
polytope. A triangle has its single GKZ vector as centre, and a
quadrilateral has the midpoint of its two GKZ vertices.

\textbf{Proof candidate.} Translate the parameters so that \(s_0=0\),
\(s_{m-1}=D\). Translation does not change \(K\), areas, or the kernel
of the three moment conditions. Let \(L(x)\) be the piecewise linear
lower boundary of the parabola polygon and set \[
 \varepsilon(x)=L(x)-x^2,\quad w(x)=Dx-L(x),\quad
 \varepsilon(x)=(x-a)(b-x)\text{ on a gap }[a,b].
\] The area is \(A=\int_0^D w(x)\,dx=S_3/6\). Integration of affine
functions over triangles gives, for every GKZ vector, \[
 \sum_iY_i=6A,\qquad \sum_i s_iY_i=6\int_Px\,dx\,dy,
 \qquad \sum_i s_i^2Y_i=6\int_Py\,dx\,dy.
 \tag{1.4}
\] The factor six is twice the area normalization times the triangle's
three vertices.

For a zero-sum vector \(u\), write \(U_j=\sum_{i\le j}u_i\). Expanding
each distance as the sum of the intervening gaps gives \[
 u^tKu=2\sum_{j=0}^{m-2}h_jU_j^2.
 \tag{1.5}
\] Indeed, the contribution of gap \(j\) is
\(-2h_j(\sum_{i\le j}u_i)(\sum_{i>j}u_i)=2h_jU_j^2\). If all \(U_j=0\),
then \(u=0\). Positive gaps therefore give positive definiteness.

Define the displayed linear term \[
 \phi_i=-6\int_0^D w(x)|x-s_i|\,dx+2Ds_i^3-s_i^4.
 \tag{1.6}
\] We first show that \(Y^tKY-2\phi^tY\) is constant over
triangulations. It suffices by flip connectivity to check a flip on
parameters \(a<b<c<e\). Orient it from diagonal \(ac\) to diagonal
\(be\), set \(d=Y'-Y\), and use the same doubled-area convention on
these four parameters. Direct cancellation of triangle areas gives \[
 (d_a,d_b,d_c,d_e)=(-[bce],[ace],-[abe],[abc]),\quad
 \delta=\sum d_i s_i^3=\prod_{i<j}(s_j-s_i).
 \tag{1.7}
\] The zeroth, first and second moments of \(d\) vanish, and \[
 \sum d_i s_i^4=\delta(a+b+c+e).
 \tag{1.8}
\] For \(H(x)=-\sum d_i|x-s_i|\), we have \(H=0\) outside \([a,e]\), \[
 \int_a^eH=0,\qquad \int_a^e xH=-\delta/3.
 \tag{1.9}
\] Here are explicit evaluations removing the quadrilateral integration
step. On each interval \([u,v]\) among \([a,b],[b,c],[c,e]\), the
quadrilateral width is \[
 W(x)=(a+e-u-v)x+uv-ae,
\] and \(H(x)\) is obtained from (1.7) by replacing \(|x-s_i|\) by
\(x-s_i\) for \(s_i\le u\), and by \(s_i-x\) for \(s_i\ge v\).
Integrating these degree-two products gives \[
 I:=\int_a^eH(x)W(x)\,dx
 =-\frac{\delta(b-c)(a-b-c+e)}{3(a-e)}.
 \tag{1.10}
\] For the GKZ vectors restricted to the two quadrilateral
triangulations, \[
 S:=\sum_iH(s_i)\frac{Y_i+Y_i'}2
 =\frac{\delta(a-2b+2c-e)(a-b-c+e)}{a-e},
\quad S-6I=\delta(a-b-c+e).
 \tag{1.11}
\] These formulas also follow by inserting \(H(a)=H(e)=0\), \[
 H(b)=2(a-b)(b-c)(b-e)(c-e),\quad
 H(c)=-2(a-b)(a-c)(b-c)(c-e)
\] into the four triangle areas of (1.7).

The three lower exterior caps of the quadrilateral have their parameter
intervals inside \([a,b]\), \([b,c]\), or \([c,e]\). On each such cap
\(H\) is affine in \(x\); hence its discrete GKZ contribution equals six
times its area integral. On the upper exterior cap all triangulation
vertices have \(H=0\). Its vertical width over \([a,e]\) is
\((D-a-e)x+ae\); (1.9) shows that its discrete-minus-integral
discrepancy is \(2\delta(D-a-e)\). Thus the total discrepancy is \[
 \delta(2D-a-b-c-e)=\sum d_i(2Ds_i^3-s_i^4).
\] Since the full discrete contribution is \(d^tK(Y+Y')/2\), this proves
\[
 d^tK(Y+Y')/2=\phi^td.
 \tag{1.12}
\] The desired sphere identity follows.

It remains to identify its centre inside the correct affine space. Let
\(\lambda_i\) be the piecewise affine hat function equal to one at
\(s_i\) and zero at all other sample parameters. On one adjacent gap of
length \(h\), \[
 \int\lambda_i=h/2,\qquad
 \int\varepsilon\lambda_i=h^3/12.
\] Consequently (1.1) is precisely \[
 c_i=\int_0^D(\beta-6\varepsilon)\lambda_i\,dx\quad(0<i<m-1).
 \tag{1.13}
\] Regard (1.6) as a function of its sample parameter \(s\). Its second
derivative is \(12\varepsilon(s)\). Its adjacent secant-slope jump at
\(s_i\) is therefore \(h_{i-1}^3+h_i^3\). The corresponding jump of
\((Kc)_i\) is \(-2c_i\). Formula (1.1) says exactly that \[
 Kc-\phi+\beta(s_i^2)_i\in\operatorname{span}(\mathbf1,(s_i)_i).
 \tag{1.14}
\] The endpoint formulas enforce the zeroth and first moments. To check
the second, put \(H_i=s_i(D-s_i)\). Its piecewise affine interpolation
is \(w\), and its endpoint values vanish. Thus (1.13) yields \[
 \sum_iH_i c_i=\int_0^D(\beta-6\varepsilon)w\,dx.
\] The three explicit integrals \[
 \int_0^D[x(D-x)]^2dx=D^5/30,\quad
 \int\varepsilon=\sum h_i^3/6,\quad
 \int\varepsilon^2=\sum h_i^5/30
\] show that \[
 \beta A=3\int_0^D\bigl([x(D-x)]^2-\varepsilon^2\bigr)dx
 =3\int w^2+6\int\varepsilon w.
\] Hence \(\sum H_i c_i=3\int w^2\), which by (1.4) equals
\(D\sum s_iY_i-\sum s_i^2Y_i\). The second moment follows. Now (1.14),
the constant sphere identity, and positive definiteness on \(V\) show
that \(c\) is the unique circumcentre in the affine GKZ space.

For interiority, let a proper diagonal have parameter endpoints \(a<b\),
and let \(Q\) be its contiguous-side polygon. Use the heights \[
 H_i=\max\{0,(s_i-a)(b-s_i)\}.
\] They are the vertex restrictions of the convex planar hinge
\(\max\{0,(a+b)x-ab-y\}\). The piecewise affine interpolation on any
triangle lies above this convex function. Equality on the whole polygon
holds exactly when the triangulation respects its ridge, namely the
diagonal \(ab\). The minimum height functional on the secondary polytope
is therefore attained exactly on that diagonal facet. On \(Q\) its
integral is \(\frac12\int_a^b w_Q^2\), and outside \(Q\) it vanishes;
thus the minimum GKZ height is \(3\int_a^b w_Q^2\).

The interpolation of the sample heights on the parameter line is
\(w_Q\), extended by zero. Equation (1.13), including cases where \(a\)
or \(b\) is an endpoint, gives \[
 \sum H_i c_i=\int_a^b(\beta(P)-6\varepsilon)w_Q\,dx.
\] Apply the already derived moment identity to \(Q\) itself and
subtract to obtain (1.3).

Finally, for at least two positive gaps with sum \(s\), let
\(R=(s^5-\sum h^5)/(s^3-\sum h^3)\). Appending a positive gap \(x\) adds
numerator and denominator with ratio \[
 \frac{(s+x)^5-s^5-x^5}{(s+x)^3-s^3-x^3}
 =\frac53(s^2+sx+x^2).
 \tag{1.15}
\] Assembling the existing gaps successively expresses \(R\) as a
positive weighted average of these increment ratios. Each is strictly
below \(5s^2/3\), whereas the new ratio is strictly above it. Thus
appending a gap strictly increases \(R\) and \(\beta\). The same holds
at either end because the formula is symmetric in the gaps. A proper
contiguous side omits at least one end gap, so \(\beta(P)>\beta(Q)\).
Every diagonal slack is strictly positive. The zero-dimensional triangle
case has no diagonal inequalities; the quadrilateral assertion follows
from uniqueness of the centre of a segment. This completes the proof
candidate.

\subsection{Lemma 2. Orthogonal cell spaces and hierarchy
directions}\label{lemma-2.-orthogonal-cell-spaces-and-hierarchy-directions}

\textbf{Statement (proof candidate).} The tangent spaces of distinct
cells of a dissection are pairwise \(K\)-orthogonal. Its face centre is
\(c_F=\sum_{C\in F}c_C\), lies in its relative interior, and is the
orthogonal projection of the full centre onto its affine hull. For every
proper face, \(n_F=c_F-c_P\) exposes exactly that face. If a binary
hierarchy splits \(C\) into \(A,B\), then \[
 q_C=c_A+c_B-c_C\ne0.
 \tag{2.1}
\] Its \(n-3\) split vectors are an orthogonal basis of \(V\).

\textbf{Proof candidate.} A dissection diagonal separates any two
distinct cells. Choose the interval side for the support of \(u\); every
parameter \(s_j\) in the other cell is outside the interval or at an
endpoint. Then \(|s_i-s_j|\) is affine in \(s_i\) on the support of
\(u\). Its zeroth and first moments vanish, giving \((Ku)_j=0\), and
therefore \(u^tKv=0\). Separation also applies to cells sharing
endpoints.

The recalled GKZ face sum, with these independent orthogonal direction
spaces, makes the sum of cell centres equidistant from all vertices of
\(F\) and interior to \(F\). Orthogonal projection of \(c_P\) onto
\(\operatorname{aff}F\) is also equidistant from those vertices, so
uniqueness identifies it with \(c_F\).

Here is the strict exposure argument needed later. At a vertex
\(v\in F\), simplicity gives, for every edge leaving \(F\), a unique
coface \(G\) of dimension \(\dim F+1\) containing that edge. The
projection difference \(c_F-c_G\) is perpendicular to \(F\) within
\(G\). Because both centres are relatively interior, it points outward
from the facet \(F\) of \(G\), pairing negatively with every leaving
edge at \(v\). The vector \(c_G-c_P\) annihilates the directions of
\(G\). Thus \(n_F\) pairs negatively with leaving edges and vanishes on
edges in \(F\). The tangent cone at a polytope vertex is generated by
its incident edge rays. It follows that the functional maximizes on
\(F\), and equality nowhere outside \(F\). In particular \(n_F\) is in
the relative interior of its normal cone, not just on its boundary.

For a split \(C\to A,B\), the centre of the split facet is \(c_A+c_B\).
Its difference from the interior centre \(c_C\) is nonzero and
perpendicular to both child tangent spaces. Additivity of the three GKZ
moments puts \(q_C\) in \(V_C\). Descendant split vectors lie in a child
tangent space; split vectors in disjoint branches lie in separated-cell
spaces. All hierarchy vectors are therefore pairwise orthogonal. There
are \(n-2\) triangular leaves and hence \(n-3\) binary split nodes. This
is \(\dim V\), so the nonzero orthogonal vectors form a basis.

\subsection{Lemma 3. Fine fan and convex hierarchy
cones}\label{lemma-3.-fine-fan-and-convex-hierarchy-cones}

\textbf{Statement (proof candidate).} (a) The rays \(n_F\) of all proper
nonempty base faces, with maximal cones indexed by complete flags of
base faces, form a complete simplicial fan. For a binary hierarchy
\(\mathcal H\), the union of the flag cones obtained by its linear
extensions is the convex pointed full-dimensional cone \[
 K_{\mathcal H}=\left\{\sum_C\alpha_Cq_C:
 \alpha_{\mathrm{parent}}\ge\alpha_{\mathrm{child}}\ge0\right\}.
 \tag{3.1}
\] Its extreme rays are exactly \(n_{F_J}=\sum_{C\in J}q_C\) for
nonempty ancestor-closed sets \(J\) of split nodes. These hierarchy
cones cover \(V\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{1}
\item
  They fit face-to-face and form a complete polyhedral fan. This last
  assertion follows from Lemma 5, after its support function is
  constructed on the fine fan.
\end{enumerate}

\textbf{Proof candidate for (a).} Each \(n_F\) is an interior ray of the
corresponding base normal cone by Lemma 2. Subdivide the boundary of
each base cone inductively, and cone its subdivision to this chosen
interior ray. Taking a compact affine section of a pointed cone shows
directly that these cones cover it and meet in common faces. Consistency
on original shared faces follows because the subdivision there was fixed
first. The base normal fan is complete, so the resulting flag fan is
complete. Increasing dimensions along a flag yield independent ray
generators, making it simplicial.

A flag corresponds to a sequence of binary splits. Forgetting the order
of splits in disjoint cells leaves a binary hierarchy; the possible flag
orders are precisely its linear extensions. If \(J\) is a performed,
ancestor-closed set of splits, cancellation of intermediate cell centres
gives \[
 n_{F_J}=\sum_{C\in J}q_C.
 \tag{3.2}
\] For a particular order \(C_1,\ldots,C_d\), its flag cone consists
exactly of coefficient vectors
\(\alpha_{C_1}\ge\cdots\ge\alpha_{C_d}\ge0\), since the coefficients of
its prefix-sum rays are consecutive differences. Sorting any
coefficients satisfying (3.1), breaking ties in ancestor order, gives a
linear extension. The union of the flag cones is therefore exactly
(3.1), a convex cone; all these unions cover \(V\).

For completeness, decompose any feasible nonzero \(\alpha\) by its
positive levels: it is a positive linear combination of indicators of
its nonempty superlevel sets, which are ancestor-closed. Every such
indicator is extreme. Indeed, in a decomposition \(\mathbf1_J=x+y\) into
feasible vectors, both summands vanish off \(J\). Along every
parent-child edge inside \(J\), the inequality in each summand and
equality in their sum force equality in each. The set \(J\) is connected
and contains the root, so both summands are constant on \(J\), hence are
multiples of \(\mathbf1_J\). Conversely the level decomposition excludes
any other extreme ray. Nonnegative coefficient coordinates make the cone
pointed; choosing strictly decreasing positive levels makes it
full-dimensional. The face-to-face conclusion (b) is established below,
without treating convex merging alone as sufficient.

\subsection{Lemma 4. Exhaustive walls and displayed rotation
coefficients}\label{lemma-4.-exhaustive-walls-and-displayed-rotation-coefficients}

\textbf{Statement (proof candidate).} Every codimension-one wall of the
fine fan is one of: commuting splits in distinct cells; two consecutive
splits of one cell (rotation); or a terminal quadrilateral flip. For a
rotation, let the two first-split directions be \(q,q'\), and let \(r\)
be the direction from the parent centre to the common three-cell face
centre. Set \[
 A=\langle q,q\rangle_K,\quad B=\langle q',q'\rangle_K,\quad
 C=\langle q,q'\rangle_K,\quad \Delta=AB-C^2.
\] Then \[
 \Delta>0,\quad r=a q+b q',\quad
 a=\frac{B(A-C)}\Delta>0,\quad
 b=\frac{A(B-C)}\Delta>0,
 \tag{4.1}
\] \[
 a+b-1=\frac{(A-C)(B-C)}\Delta>0.
 \tag{4.2}
\] Assign supports \(h_F(T)=T^n-\sum_{D\in F}T^{|D|}\). If \(P\) is the
local parent and \(\mathcal A,\mathcal B\) its two binary split
partitions with common three-cell refinement \(\mathcal R\), the
rotation bend is \[
 p(T)=(a+b-1)T^{|P|}
       -a\sum_{D\in\mathcal A}T^{|D|}
       -b\sum_{D\in\mathcal B}T^{|D|}
       +\sum_{D\in\mathcal R}T^{|D|}.
 \tag{4.3}
\] Its leading term is \((a+b-1)T^{|P|}\). Commuting walls have
identically zero bend. Quadrilateral walls have bend \(2T^4-4T^3\).

\textbf{Proof candidate.} A codimension-one fine cone is a complete flag
with one rank omitted. For an intermediate omitted rank, the surrounding
dissections differ by adding two diagonals. If they lie in distinct
cells, they commute. Otherwise they cut a single cell into three; its
dual graph is a three-vertex path, and the two possible intermediate
ranks are the two orders of inserting those diagonals. At the terminal
omitted rank, the common base face is an edge, so it consists of a
quadrilateral triangulation flip. This includes the first-rank case by
adjoining the unsplit dissection, whose normal and support are zero. For
\(n=4\) the terminal wall is the origin. No fourth type occurs.

For a rotation, work in the secondary polytope of the local parent. The
two first-split faces are distinct facets meeting in a codimension-two
face. Their outward normals \(q,q'\) are linearly independent by
simplicity. Their Gram determinant is positive. The vector \(r\) is the
strictly exposing normal of the common face by Lemma 2. The
codimension-two normal cone is the positive span of \(q,q'\), so
\(r=a q+b q'\) with \(a,b>0\).

Projection to either split facet gives \[
 \langle q,r\rangle=A,\quad \langle q',r\rangle=B.
\] Solving the two-by-two system \(Aa+Cb=A\), \(Ca+Bb=B\) gives (4.1).
In particular \(A-C>0\) and \(B-C>0\), proving (4.2) by expansion. There
is also a geometric strictness check: \(r-q\) is a nonzero child split
vector perpendicular to \(q\), and similarly for \(q'\), so \[
 \|r\|^2>A,B,\qquad \|r\|^2=aA+bB<(a+b)\|r\|^2.
\] Both derivations give \(a+b>1\).

To verify the sign and its embedding in a longer flag, let \(s\) be the
preceding dissection ray. The four local rays are \(s,s+q,s+q',s+r\),
and \[
 s+r=a(s+q)+b(s+q')+(1-a-b)s.
 \tag{4.4}
\] Let \(L\) interpolate the support on the flag cone containing
\(s+q\). Write \(g_1=h_{s+q}-h_s\), \(g_1'=h_{s+q'}-h_s\),
\(g_2=h_{s+r}-h_s\), where the subscripts designate these dissection
rays. Then \[
 b\,[h_{s+q'}-L(s+q')]=a g_1+b g_1'-g_2=p(T).
 \tag{4.5}
\] The multiplier \(b\) is positive. All other cells cancel in the
support differences. This proves precisely that \(p(T)>0\) is the
convex-wall condition; it does not rely on a guess about the embedding
of a two-dimensional picture. Every child cell is smaller than its
parent, so its exponent is lower.

For commuting splits, the ray relation is a parallelogram and the
support sums agree identically. For a terminal flip the quadrilateral
centre is the midpoint, so the two new rays have sum twice the preceding
ray, and the support defect is \(2(T^4-2T^3)\). This completes all wall
types.

\subsection{Lemma 5. An explicit sufficient parameter and exact
incidence}\label{lemma-5.-an-explicit-sufficient-parameter-and-exact-incidence}

\textbf{Statement (proof candidate).} For the fixed rational parameter
list, enumerate all subpolygons and all pairs of compatible diagonals in
each. Using the explicit rational formula (4.3), collect equal
exponents: \[
 p_w(T)=\ell_wT^{d_w}+\sum_{j<d_w}c_{w,j}T^j,\quad \ell_w>0,
\] \[
 B(n,t)=\max_w\frac{\sum_{j<d_w}|c_{w,j}|}{\ell_w},\qquad
 T_*=\max\{3,1+\lfloor B(n,t)\rfloor\},
 \tag{5.1}
\] with maximum zero if there are no rotation walls. This is an explicit
finite rational function rule in \(n\) and the input gaps, using only
the displayed centres and two-by-two Gram expressions. Every rational
\(T>\max\{2,B(n,t)\}\), in particular \(T_*\), works.

There is also a closed, deliberately coarse bound without wall
enumeration. Let \(L\) be the least positive integer clearing all
rational gap denominators, and \(R=L(t_{n-1}-t_0)\). Then the integer \[
 T_{\rm closed}=3+5\cdot10^{18}n^4R^{86}
 \tag{5.2}
\] is sufficient. The useful bound in computations is (5.1), not (5.2).

For either choice, the vertices \[
 X_{\mathcal H}=\sum_{C\to A,B\text{ in }\mathcal H}
 \frac{T^{|C|}-T^{|A|}-T^{|B|}}{\|q_C\|_K^2}\,q_C
 \tag{5.3}
\] form a rational full-dimensional polytope \(Q\subset V\). Its vertex
normal cones are exactly \(K_{\mathcal H}\); its facets are exactly the
dissection rays; and a vertex is incident to a facet exactly when that
dissection is a frontier of the hierarchy. Its full face lattice is
consequently the prescribed cosmohedron lattice.

\textbf{Proof candidate.} For \(T>1\), \[
 p_w(T)\ge \ell_wT^{d_w-1}\left(T-
 \frac{\sum_{j<d_w}|c_{w,j}|}{\ell_w}\right)>0.
 \tag{5.4}
\] This is the \textbf{sum} of absolute lower coefficients after
collecting powers. Merely exceeding each individual coefficient ratio is
not the bound being used. The flip bends are positive for \(T>2\).

For (5.2), translate and scale parameters to increasing integers in
\([0,R]\). Wall coefficients are unchanged: GKZ centres and \(q\) scale
by the cube of the parameter scale, the kernel scales linearly, and Gram
entries scale by its seventh power. For any cell of integer span
\(D\le R\), (1.1)--(1.2) give a common integer denominator dividing
\(10D S_3\le10R^4\). Interiority gives nonnegative centre coordinates,
and their sum is \(6A=S_3\le R^3\). Child centre sums have the same
total as their parent centre. Hence \(|q_i|\le R^3\), and a common
denominator for \(q\) is at most \(M=(10R^4)^3=10^3R^{12}\).

For two wall vectors, \(A-C>0\) is a rational number whose denominator
divides \(d_q^2d_{q'}\), hence is at most \(M^3\); similarly
\(B-C\ge M^{-3}\). Also \(A,B\le n^2R^7\), and
\(\Delta\le AB\le n^4R^{14}\). Therefore \[
 \ell=a+b-1=\frac{(A-C)(B-C)}\Delta
 \ge \frac1{10^{18}n^4R^{86}}.
\] The sum of absolute lower coefficients in (4.3) is at most
\(2a+2b+3\), even before like powers are collected. Thus \[
 B_w\le\frac{2(a+b)+3}{a+b-1}=2+\frac5\ell
 \le 2+5\cdot10^{18}n^4R^{86}<T_{\rm closed}.
\] This proves the closed bound without asserting it is sharp.

Define a homogeneous piecewise linear function on the complete fine fan
by prescribing \(h_F\) on every ray. Simpliciality makes its
interpolation unique and continuous. For the split coefficient
\(b_C=T^{|C|}-T^{|A|}-T^{|B|}\), telescoping gives
\(h_{F_J}=\sum_{C\in J}b_C\). Orthogonality then shows that its linear
function on each hierarchy cone is exactly
\(u\mapsto\langle X_{\mathcal H},u\rangle_K\), with (5.3).

All commuting walls are linear, all other walls strictly convex by Lemma
4 and (5.4). On a generic line the slopes of the resulting piecewise
affine restriction are nondecreasing at every crossing, so the function
is convex. Any nongeneric segment is a limit of generic ones, and
continuity proves its convexity too. Thus this homogeneous function is
the support function of the convex hull of its finitely many gradients
(5.3).

Its maximal domains of linearity are exactly the hierarchy cones. The
flags of a fixed hierarchy are connected by swaps of adjacent
incomparable elements: move the first element of one linear extension
leftward through the incomparable preceding elements of another, and
induct. These are precisely the commuting walls. A larger
full-dimensional domain cannot combine different hierarchy cones: a
generic path in its interior would cross a noncommuting fine wall, where
the bend is strict. This also excludes equal gradients for two distinct
hierarchies. \textbf{This proves Lemma 3(b)}, because these maximal
linearity cones, together with their faces, are the normal fan of a
polytope.

The support is positive on nonzero directions. Indeed, for \(k=|C|\),
the children satisfy \(|A|+|B|=k+2\) and \(3\le|A|,|B|\le k-1\).
Convexity of \(x\mapsto T^x\) gives \[
 T^{|A|}+T^{|B|}\le T^{k-1}+T^3.
\] For \(k=4\), \(b_C=T^3(T-2)>0\). For \(k\ge5\),
\(b_C\ge T^k-T^{k-1}-T^3>T^{k-1}-T^3>0\). In any cone (3.1) a nonzero
direction has some positive coefficient; hence its support
\(\sum\alpha_Cb_C\) is positive. Compactness of the unit sphere gives a
uniform positive lower bound. The half-space description of a convex
body by its support function then puts a ball about zero inside \(Q\).
Thus \(\dim Q=n-3\).

The extreme-ray description in Lemma 3 now identifies all normal-fan
rays as the \(n_F\), with no extra facets. Distinct dissection faces
have distinct exposing rays by Lemma 2. A ray is a face of
\(K_{\mathcal H}\) exactly when its frontier cells occur in
\(\mathcal H\). The vertex-facet relation is precisely the recalled one.
The face lattice of a bounded polytope is determined by its full
vertex-facet incidence (faces are intersections of the facets containing
them); the recalled cosmohedron theorem therefore identifies the full
lattice. This conclusion is not inferred from tests of local incidence
alone.

For comparison, equal spacing gives \(B(9,t)=1419/32\), \(T_*=45\), and
\(B(12,t)=6279/68\), \(T_*=93\), as exact finite checks. The formulas do
not supply a universal fixed numerical \(T\). For parameters
\((0,1,2,3,N)\) and diagonals \((0,2),(0,3)\), \[
 a=\frac4{N^2-3N+4},\quad
 b=\frac{(N-1)(N-2)}{N^2-3N+3},
\] \[
 p_N(T)=(a+b-1)T^5-(a+b)T^4+(3-a-b)T^3.
 \tag{5.5}
\] At \(N=19,T=100\), this is \(-39852000000/23639\). The finite family
check is positive for \(4\le N\le18\). No earliest failure among all
walls is asserted.

\subsection{Lemma 6. Prescribed affine Cartesian factors on every
facet}\label{lemma-6.-prescribed-affine-cartesian-factors-on-every-facet}

\textbf{Statement (proof candidate).} Let a facet dissection \(F\) have
\(k\ge2\) cells \(C_1,\ldots,C_k\). Its vertices have a full labelled
grid decomposition \[
 X(\mathcal H_1,\ldots,\mathcal H_k,\mathcal B)
 =\sum_{i=1}^kU_i(\mathcal H_i)+W(\mathcal B),
 \tag{6.1}
\] where \(U_i\) is the same vertex formula (5.3) on the cell \(C_i\),
and \(\mathcal B\) ranges over maximal bracketings of the dissection
dual tree. The direction spaces of all factors are mutually orthogonal.
Their dimensions are \[
 |C_1|-3,\ldots,|C_k|-3,k-2,
 \qquad\sum_i(|C_i|-3)+(k-2)=n-4.
 \tag{6.2}
\] The facet is therefore affinely isomorphic to the Cartesian product
with the prescribed cosmohedron and bracket-associahedron factors.

\textbf{Proof candidate.} A maximal hierarchy containing \(F\) restricts
to an independent maximal hierarchy inside every cell, and a hierarchy
above those cells, treated as terminal blocks. Conversely, any such
choices assemble into exactly one maximal hierarchy containing \(F\):
replace each terminal block of the upper hierarchy by its chosen
internal hierarchy. This is a bijection, including triangular cells
whose factor has one vertex.

To identify the upper factor without an unspecified link convention, let
\(G\) be the dual tree of \(F\). A union of its cells is a polygon
precisely when its selected cells form a connected subtree. One
direction follows from connectivity of the union across interior edges.
For the other, cutting the remaining tree edges realizes the union as an
intersection of the appropriate chord half-planes inside the original
convex polygon, hence as a convex subpolygon. A nontrivial such union
corresponds to the nonempty edge set of its subtree, a bracket. Two
hierarchy unions are nested or lie in disjoint cell blocks; their
brackets are respectively nested or have disjoint vertex sets.
Conversely compatible brackets give these nested/disjoint unions.
Maximal upper binary hierarchies correspond to maximal bracketings:
deleting a splitting edge divides the tree into two components and the
construction recurses. Equivalently, connected edge sets are tubes of
the line graph \(L(G)\), and vertex-disjoint edge subgraphs are disjoint
nonadjacent tubes. This is the bracket convention in the recalled
Proposition 5.3.

Separate the summands of (5.3) into nodes inside the cells and nodes
above their frontier. The internal sums are exactly the \(U_i\) in
(6.1). They depend only on \(\mathcal H_i\) and lie in \(V_{C_i}\). Each
upper-node split vector lies in the tangent space of its parent. A
frontier cell inside the parent lies in one of its children, possibly
equal to a child, so the split direction is perpendicular to its
\(V_{C_i}\) by Lemma 2. A frontier cell outside the parent is a
different cell of the dissection obtained by merging the parent's
cells, so it is separated from the parent by a diagonal, and the
separated-cell orthogonality of Lemma 2 gives the same conclusion. Hence its sum \(W\) lies in \[
 E=\left(\bigoplus_iV_{C_i}\right)^{\perp_K}\cap V.
\] It depends only on the upper bracketing. The \(V_{C_i}\) are pairwise
orthogonal, and they are perpendicular to \(E\). All tuples occur, so
taking convex hulls in (6.1) gives the sum of independently chosen
factor polytopes in complementary direction spaces, which is an affine
Cartesian product. Every labelled mixed difference vanishes. Orthogonal
projection onto the factor direction spaces recovers each tuple, so no
additional vertex identifications occur.

All walls of a cell appear in (5.1) for the full polygon, so the same
\(T\) makes its internal factor full-dimensional by Lemma 5; its
dimension is \(|C_i|-3\). Each factor vertex remains a vertex in this
complementary-space sum. The facet itself has dimension \(n-4\). Since a
dissection into \(k\) cells has \(k-1\) diagonals, \[
 \sum_i|C_i|=n+2(k-1),\quad
 \sum_i(|C_i|-3)=n-k-2.
\] Thus the upper factor has dimension \(k-2\); the independent ranks
add exactly to the facet dimension. The inherited combinatorial factor
labels come from the displayed bijection and the full incidence
established in Lemma 5. This proves the prescribed affine product,
rather than merely parallelogram identities for selected four-tuples.

\medskip\noindent{\small Version 2: Proof candidate~\ref{prop:criterion} has a hypothesis that was missing. Section~\ref{sec:definitions} now gives the argument about the order of histories. Three smaller statements are corrected.\par}

\end{document}